\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Higher-arity good-box expansions, strict right-monotonicity on circle and fraction graphs, and perturbed P0-lattices for Shannon capacity},
  pdfauthor={Tejasvi Singh Tomar}
}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\lex}{\mathrm{lex}}
\newcommand{\grp}{\mathrm{grp}}
\newcommand{\homr}{\mathrm{hom}}
\newcommand{\TM}{\mathrm{TM}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Good-box expansions, circle-graph monotonicity, and \texorpdfstring{$P_0$}{P0}-lattices]{Higher-arity good-box expansions, strict right-monotonicity on circle and fraction graphs, and perturbed \texorpdfstring{$P_0$}{P0}-lattices for Shannon capacity}
\author{Tejasvi Singh Tomar}
\date{December 25, 2026 (version 2)}

\begin{document}

\begin{abstract}
We study the Shannon capacity $\Theta$ and subgroup Shannon capacity $\Theta_{\grp}$ of odd-cycle complements, fraction graphs $E_{p/q}$, and open and closed circle graphs $E_x^{\mathrm{o}}$ and $E_x^{\mathrm{c}}$. Extending Zhu's good-box method, we show that a two-parameter family of higher-arity good-box expansions, first posted by Davis, reduces the dimension $r_n$ by a constant fraction for large $n$ and improves the lower bound for the excess $\Theta(\overline{C_{2n+1}}) - 2$ by a doubly exponential factor. We show that every binary good box lifts to a rooted edge-coloring into bracelet graphs. Combined with an embedding by shifts on the torus, this proves that $\Theta(E_x^{\mathrm{o}})$ increases strictly from the right whenever the capacity at $x$ is attained at a finite power; this includes all integers $k \ge 2$ and $5/2$. It also shows that $\Theta(E_x^{\mathrm{c}})$ is never attained at any finite power for $x > 2$. Introducing $k$-ary good boxes reduces the dimension exponent at integers $k \ge 3$ by a factor of $1/\log_2 k$. We also prove both $P_0$-matrix perturbation conjectures of Buys, Polak, and Zuiddam in a five-parameter generalization, and show that the cyclic subgroups of order $2^{2^k}+1$ generated by doubling orbits lower the threshold for $\sup_{a/b=p/q}\Theta_{\grp}(E_{a/b}) > 2$ below $5/2$ to the reciprocal of the Prouhet--Thue--Morse constant. For expansions that replace one side $m$ by $k$ new sides, we show that the smallest new side is at most $m + 2^{k-1}$ if the parity of the coordinate sum of a new point depends only on the old coordinate. Finally, we show that the Shannon capacity of the complement of the Gr\"otzsch graph is at least $13^{1/3} = 2.3513\ldots$; the best previous lower bound known to us was Simonyi's $28^{1/4} = 2.3003\ldots$.
\end{abstract}

\maketitle
\enlargethispage{2pt}

\section{Introduction and main results}

The \emph{strong product} $G \boxtimes H$ of two graphs $G$ and $H$ has vertex set $V(G) \times V(H)$, with distinct vertices $(u, u')$ and $(v, v')$ adjacent if and only if ($u = v$ or $uv \in E(G)$) and ($u' = v'$ or $u'v' \in E(H)$). Write $G^{\boxtimes d}$ for the $d$-th strong product power and $\alpha(G)$ for the independence number. The \emph{Shannon capacity} of $G$, introduced by Shannon~\cite{Sha56}, is
\[
  \Theta(G) := \sup_{d \ge 1} \alpha(G^{\boxtimes d})^{1/d} = \lim_{d \to \infty} \alpha(G^{\boxtimes d})^{1/d}.
\]
Even for small circulant graphs, exact values of $\Theta$ remain largely unknown: Lov\'asz~\cite{Lov79} proved $\Theta(C_5) = \sqrt{5}$, whereas $\Theta(C_{2n+1})$ and $\Theta(\overline{C_{2n+1}})$ remain open for every $n \ge 3$.

A unifying framework for cycles and their complements is given by the \emph{fraction} (or \emph{circular}) graphs and infinite \emph{circle graphs} studied in~\cite{Pol20,dBBZ24,BPZ25}. For positive integers $p, q$ with $p/q \ge 2$, the fraction graph $E_{p/q}$ has vertex set $\Z_p = \Z/p\Z$, with distinct $u, v \in \Z_p$ adjacent if and only if their circular distance
\[
  d_p(u, v) := \min\bigl((u - v) \bmod p,\; (v - u) \bmod p\bigr)
\]
satisfies $d_p(u, v) < q$. Thus $E_{p/1} \cong \overline{K_p}$, $E_{p/2} \cong C_p$, and $E_{(2n+1)/n} \cong \overline{C_{2n+1}}$ (via $u \mapsto nu \bmod (2n+1)$); in general, the complement $\overline{E_{p/q}}$ is the circular complete graph $K_{p/q}$. For real $x \ge 2$, let $\T = \R/\Z$ carry the circular metric $d_{\T}(u, v) := \min_{z \in \Z} |u - v - z| \in [0, 1/2]$. The \emph{open} circle graph $E_x^{\mathrm{o}}$ (resp.\ \emph{closed} circle graph $E_x^{\mathrm{c}}$) has vertex set $\T$, with distinct $u, v \in \T$ adjacent if and only if $d_{\T}(u, v) < 1/x$ (resp.\ $d_{\T}(u, v) \le 1/x$). For rational $p/q \ge 2$, the graphs $E_{p/q}$ and $E_{p/q}^{\mathrm{o}}$ are cohomomorphically equivalent~\cite{dBBZ24}, so $\alpha(E_{p/q}^{\boxtimes d}) = \alpha((E_{p/q}^{\mathrm{o}})^{\boxtimes d})$ for all $d \ge 1$ and $\Theta(E_{p/q}) = \Theta(E_{p/q}^{\mathrm{o}})$ depends only on the ratio $p/q$ and is nondecreasing in $p/q$. For any Cayley graph $H$ on an abelian group (in particular $E_{p/q}$ on $\Z_p$), Buys, Polak, and Zuiddam~\cite{BPZ25} define the \emph{subgroup independence number} $\alpha_{\grp}(H)$ as the maximum cardinality of an independent set that is a subgroup, and the \emph{subgroup Shannon capacity} $\Theta_{\grp}(H) := \sup_{d \ge 1} \alpha_{\grp}(H^{\boxtimes d})^{1/d}$.

Bohman and Holzman~\cite{BH03} proved that $\Theta(\overline{C_{2n+1}}) > 2$ for every $n \ge 2$ via $\alpha(\overline{C_{2n+1}}^{\boxtimes 2^{n-1}}) \ge 2^{2^{n-1}} + 1$. Zhu~\cite{Zhu25} subsequently introduced \emph{good boxes} $B(n_1,\dots,n_k)$ and an $(m; m+1, 2m)$-expansion showing that $B(n^{r_n})$ is good, where $r_n = b(2n-2) = \exp\!\bigl(\frac{(\log n)^2}{2\log 2}(1+o(1))\bigr)$ is the number of binary partitions of $2(n-1)$ (OEIS A000123), which yields $\Theta(\overline{C_{2n+1}}) \ge (2^{r_n}+1)^{1/r_n}$ and multicolor homomorphism Ramsey bounds $R_{\homr}^{r_n}(C_{2n-1}) \ge 2^{r_n} + 2$ (extending Day and Johnson~\cite{DJ17}). Meanwhile, de~Boer, Buys, and Zuiddam~\cite{dBBZ24} proved that $p/q \mapsto \Theta(E_{p/q})$ is right-continuous on $\Q_{\ge 2}$, and asked in Remark~3.10 when $\Theta(E_{p/q})$ is strictly decreasing along sequences $p_j/q_j \searrow a/b$; previously, strict increase from the right was known only at $a/b = 2$ via~\cite{BH03,Zhu25}. Buys, Polak, and Zuiddam~\cite{BPZ25} also proved $\lim_{p/q \to \infty} (p/q - \Theta_{\grp}(E_{p/q})) = 0$ via $P_0$-matrix lattice constructions, leaving open both a perturbation conjecture subsuming Bohman's family~\cite{Boh05} inside their $P_0$-matrix framework and the question of whether $p/q \mapsto \sup_{a/b=p/q}\Theta_{\grp}(E_{a/b})$ is strictly increasing at $p/q = 2$ (\cite[Problem~5.2]{BPZ25}).

In this paper we establish the following results on these and related problems; the last two are new in version~2:

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.8em]
  \item \textbf{Higher-arity good-box expansions (Section~\ref{sec:zhu}).} For every integer $t \ge 2$ and $m \ge 1$, Proposition~\ref{prop:psi-mt} gives an explicit $1 \to (t+2)$ expansion
  \[
    \bigl(m;\; m + t,\; 2m + 1,\; 2m + 3,\; \dots,\; 2m + 2t - 1,\; c(m,t)\bigr),
    \qquad c(m,t) := \left\lfloor \frac{2tm - 1}{t - 1} \right\rfloor.
  \]
  This family was found earlier by Davis~\cite{Dav26}, who posted it on December~11, 2026, together with a proof that $c(m,t)$ is the largest possible last side for the given other coordinates. We found the family independently; version~1 of this paper did not cite Davis's work. At $(m,t) = (1,2)$ the family specializes to Zhu's sporadic box $B(3,3,3,5)$ up to coordinate permutation. The resulting good-box dimension $d_n$ satisfies $d_n < r_n$ for $n = 7$ and all $n \ge 9$, and $d_n \le (1 - 692/117507) r_n$ for $n \ge 26$, by a purely elementary argument. Via exact rational Abel summation we also obtain $d_n < 0.8836\, r_n$ for all $n \ge 3000$ (Theorem~\ref{thm:zhu-main}). Consequently, in Corollary~\ref{cor:zhu-excess} the capacity excess $\Theta(\overline{C_{2n+1}}) - 2$ is greater than Zhu's bound by a factor of more than $2^{r_n - d_n}$, which exceeds $2^{0.116\, r_n}$ for $n \ge 3000$.

  \item \textbf{Bracelet lifting and monotonicity on circle and fraction graphs (Section~\ref{sec:frac}).} By Lemma~\ref{lem:bracelet-lift}, every binary good box $B(n_1,\dots,n_d)$ lifts to a rooted $d$-edge-coloring of $K_{M^d+1}$ into the bracelet graphs $B_{M,n_i}$ of Luo and Xu~\cite{LX26} for every integer $M \ge 2$. This gives a short proof of~\cite[Section~4]{LX26}. It also transfers the saving in the number of colors from Theorem~\ref{thm:zhu-main} to Luo--Xu's diameter Ramsey problem $L_r(k)$ for all $r \ge 2$. Combining Lemma~\ref{lem:bracelet-lift} with an embedding of $B_{M,n}$ by shifts on the torus, we obtain Theorem~\ref{thm:finite-power}: for all real $x' > x \ge 2$ and every $m \ge 1$,
  \[
    \Theta(E_{x'}^{\mathrm{o}}) \ge \Theta(E_{x'}^{\mathrm{c}}) > \alpha\bigl((E_x^{\mathrm{o}})^{\boxtimes m}\bigr)^{1/m},
  \]
  attained at the finite power $m D$. As a consequence (Corollary~\ref{cor:strict-attained}), $x \mapsto \Theta(E_x^{\mathrm{o}})$ increases strictly from the right at every point where $\Theta$ is attained at a finite power---in particular at every integer $k \ge 2$ and at $a/b = 5/2$ ($C_5$, where $\Theta = \sqrt{5}$). This resolves~\cite[Remark~3.10]{dBBZ24} at every fraction graph whose Shannon capacity is currently known~\cite{Pol20}. It also follows that any interval of constancy for $y \mapsto \Theta(E_y^{\mathrm{o}})$ consists of points where $\Theta$ is not attained (Corollary~\ref{cor:dichotomy}), and that $\Theta(E_x^{\mathrm{c}})$ is never attained at any finite power for any real $x > 2$ (Corollary~\ref{cor:closed-nonattain}). Near $C_5$, we sharpen the bracelet parameter by a factor of $5$ in Proposition~\ref{prop:c5-line} using a line generated by a cyclic subgroup.

  \item \textbf{$k$-ary good boxes (Section~\ref{sec:kary}).} Generalizing Zhu's boxes from $k = 2$ to every integer $k \ge 2$, we define $k$-ary good boxes $B_k(n_1,\dots,n_d)$ and construct in Proposition~\ref{prop:kary-exp} the explicit $(m; m+k-1, km)$-expansion $\psi(s,j) = (s+kj, ks-j)$. Theorem~\ref{thm:kary-main} gives $\alpha(E_{(kn+1)/n}^{\boxtimes d}) \ge k^d + 1$ for $d = d_n^{(k)} = F_k(\lceil (n-1)/(k-1) \rceil)$, where $F_k(0) = 1$ and $F_k(m) = F_k(m-1) + F_k(\lceil (m-1)/k \rceil)$, with elementary two-sided bounds that imply
  \[
    \log d_n^{(k)} = \frac{(\log n)^2}{2 \log k} + O_k(\log n \log\log n).
  \]
  Thus $d_n^{(k)} = b(2n-2)^{1/\log_2 k + o(1)}$, a super-polynomial dimension reduction for every $k \ge 3$.

  \item \textbf{The $P_0$-matrix perturbation conjectures of Buys, Polak and Zuiddam (Section~\ref{sec:p0}).} For all integers $d \ge 3$, $b \ge 1$, and $k, t, r \ge 0$ with $k + t \ge 1$, we show in Theorem~\ref{thm:bpz-pert} that the perturbed matrix $B' = B_{d,k,b,r,s} + s \tilde{C}_b(I_d - C_b)^{-1}$ with $s = t b^{d-2}$ has determinant $p'$ and an integer inverse multiple $A' = p'(B')^{-1}$. Unlike~\cite[Theorem~1.7]{BPZ25}, we do not require $r \le b$. Moreover, the shifted matrix $X' = A' - q' I_d$ is supported on five bands or entries whose digraph has only three directed cycles. This yields closed-form nonnegative formulas for all $2^d$ principal minors and shows that the minimum distance is $\lambda_\infty(L(A')) = q'$. Taking $(b, r, t) = (2, 1, 1)$ in Theorem~\ref{thm:bpz-pert} gives Corollary~\ref{cor:bpz-conj}, which resolves both conjectures of~\cite[Section~5, Perturbations]{BPZ25} for all $d \ge 3$ and $\ell \ge 1$, while general $(b,r,t)$ extends Bohman's construction~\cite{Boh05} to arbitrary fraction graphs.

  \item \textbf{Subgroup capacity near $2$ and the Thue--Morse sequence (Section~\ref{sec:tm}).} While~\cite[Theorem~1.7]{BPZ25} gives no subgroup capacity lower bound strictly above $2$ for $p/q < 5/2$, in Theorem~\ref{thm:tm-group} we prove by induction on the Thue--Morse substitution that the cyclic subgroup
  \[
    G_{2^k} := \bigl\langle (1, 2, \dots, 2^{2^k-1}) \bmod (2^{2^k}+1) \bigr\rangle \le \Z_{2^{2^k}+1}^{2^k}
  \]
  of order $2^{2^k}+1$ has $L_\infty$ minimum distance equal to $T_k + 1$, where $(T_k+1)/(2^{2^k}+1)$ increases strictly to the Prouhet--Thue--Morse constant $\tau_{\TM}$. From this we deduce in Corollary~\ref{cor:tm-thresh} that $\sup_{a/b=p/q}\Theta_{\grp}(E_{a/b}) > 2$ for every rational $p/q > 1/\tau_{\TM} \approx 2.4245$. This lowers the known threshold strictly below $5/2$.

  \item \textbf{An upper bound for expansions split by weight (Section~\ref{sec:barrier}).} In an $(m; a_1, \dots, a_k)$-expansion $\psi$ the residue vectors modulo $2$ of the points $\psi(s, i)$ with odd $s$ form one half of $\{0,1\}^k$, and those with even $s$ form the other half. If the two halves are the vectors of even and of odd weight, then $\min_i a_i \le m + 2^{k-1}$ (Theorem~\ref{thm:weight-split}). For arbitrary expansions, Davis~\cite{Dav26} proved that $\min_i a_i \le m + O_k(\sqrt m)$.

  \item \textbf{The complement of the Gr\"otzsch graph (Section~\ref{sec:grotzsch}).} Let $G$ be the Gr\"otzsch graph. Theorem~\ref{thm:grotzsch} gives $\alpha(\overline G^{\boxtimes 3}) = 13$ and $\alpha(\overline G^{\boxtimes 4}) \ge 29$. Hence $\Theta(\overline G) \ge 13^{1/3} = 2.3513\ldots$, while the bound of Simonyi~\cite{Sim20} was $28^{1/4} = 2.3003\ldots$.
\end{enumerate}

All proofs in Sections~\ref{sec:zhu} to~\ref{sec:barrier} are given in full, except that a few known results are quoted with a reference; only the numerical constants in Theorem~\ref{thm:zhu-main}(4) rely on exact rational arithmetic. In Section~\ref{sec:grotzsch} the upper bound uses the theta number of Lov\'asz~\cite{Lov79} and a theorem of Csonka and Simonyi~\cite{CS24}, and the bound for the fourth power uses a computer check of $406$ pairs. Verification scripts checking the Abel summation bounds in Theorem~\ref{thm:zhu-main}(4), Tables~\ref{tab:zhu}, \ref{tab:kary} and~\ref{tab:grotzsch}, and finite instances of the constructions are provided in the ancillary files.

Throughout, we write $[N] := \{1, 2, \dots, N\}$ for positive integers $N$, and use $\log$ for the natural logarithm.

\section{Higher-arity good-box expansions}
\label{sec:zhu}

We work in Zhu's good-box framework~\cite{Zhu25}. For positive integers $k$ and $n_1, \dots, n_k$, define the \emph{box}
\[
  B(n_1, \dots, n_k) := [2n_1] \times \cdots \times [2n_k]
\]
with \emph{boundary} $\partial B(n_1, \dots, n_k) := \{x \in B(n_1, \dots, n_k) : \exists i \in [k],\; x_i \in \{1, 2n_i\}\}$. For $x, y \in B(n_1, \dots, n_k)$, write $x \sim y$ if $x = y$ or $|x_i - y_i| = 1$ for at least one $i \in [k]$. The box $B(n_1, \dots, n_k)$ is \emph{good} if there exists a subset $S \subseteq \partial B(n_1, \dots, n_k)$ (a \emph{skeleton}) of cardinality $2^k$ such that $x \sim y$ for all $x, y \in S$. By parity, distinct points with the same residue vector in $\{0, 1\}^k$ cannot satisfy $|x_i - y_i| = 1$ in any coordinate, so every skeleton contains exactly one point in each of the $2^k$ parity classes in $\{0, 1\}^k$.

We use two basic properties of good boxes (proved in full generality for all $k \ge 2$ in Section~\ref{sec:kary}, Lemmas~\ref{lem:kary-link} and~\ref{lem:kary-down}, and originally in~\cite[Propositions~2.2, 2.3, and~1.2]{Zhu25}):
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Downward closure:} if $B(n_1, \dots, n_k)$ is good and $n_1 > 1$, then $B(n_1 - 1, n_2, \dots, n_k)$ is good.
  \item \emph{Capacity and Ramsey consequences:} if $B(n^k)$ is good, then $\alpha(\overline{C_{2n+1}}^{\boxtimes k}) \ge 2^k + 1$, hence $\Theta(\overline{C_{2n+1}}) \ge (2^k + 1)^{1/k}$; moreover, for $n \ge 2$, the multicolor homomorphism Ramsey number satisfies $R_{\homr}^k(C_{2n-1}) \ge 2^k + 2$~\cite[Proposition~1.2]{Zhu25}.
\end{itemize}

Let $r_n := b(2n-2)$ denote the number of partitions of $2(n-1)$ into powers of $2$ (OEIS A000123; $b$ is OEIS A018819). Equivalently, defining $f_n : \Z_{\ge 1} \to \Z_{\ge 1}$ by
\[
  f_n(a) := 1 \quad (a \ge n), \qquad f_n(a) := f_n(a+1) + f_n(2a) \quad (1 \le a < n),
\]
we have $f_n(1) = r_n$ (see also Theorem~\ref{thm:kary-main}(1) at $k = 2$), and $f_n$ is nonincreasing. Zhu~\cite{Zhu25} proved that $B(n^{r_n})$ is good via an $(m; m+1, 2m)$-expansion. We use expansions of arbitrary arity $1 \to k$, as Davis~\cite{Dav26} does.

\begin{definition}\label{def:1tok}
For positive integers $m, k$ and $a_1, \dots, a_k$, an \emph{$(m; a_1, \dots, a_k)$-expansion} is an injective map $\psi : B(m) \times [2^{k-1}] \to B(a_1, \dots, a_k)$ such that:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $\psi(\partial B(m) \times [2^{k-1}]) \subseteq \partial B(a_1, \dots, a_k)$;
  \item for all $s, s' \in B(m)$ with $s \sim s'$ and all $i, j \in [2^{k-1}]$, we have $\psi(s, i) \sim \psi(s', j)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:comp}
If $B(n_1, \dots, n_r)$ is good and there exists an $(n_r; a_1, \dots, a_k)$-expansion $\psi$, then the box $B(n_1, \dots, n_{r-1}, a_1, \dots, a_k)$ is good.
\end{lemma}

\begin{proof}
Let $S \subseteq \partial B(n_1, \dots, n_r)$ be a skeleton of size $2^r$, and define
\[
  S' := \{(x', \psi(x_r, i)) : (x', x_r) \in S,\; i \in [2^{k-1}]\} \subseteq B(n_1, \dots, n_{r-1}, a_1, \dots, a_k).
\]
Since $\psi$ is injective, distinct triples $(x', x_r, i) \neq (y', y_r, j)$ map to distinct elements of $S'$, so $|S'| = 2^r \cdot 2^{k-1} = 2^{r+k-1}$. For $(x', x_r) \in S \subseteq \partial B(n_1, \dots, n_r)$, either $x' \in \partial B(n_1, \dots, n_{r-1})$ or $x_r \in \partial B(n_r)$; in the latter case $\psi(x_r, i) \in \partial B(a_1, \dots, a_k)$ by~(1), so $S' \subseteq \partial B(n_1, \dots, n_{r-1}, a_1, \dots, a_k)$.

Finally, let $(x', x_r, i) \neq (y', y_r, j)$ with $(x', x_r), (y', y_r) \in S$. If $x' \neq y'$ and $x' \sim y'$, then $(x', \psi(x_r, i)) \sim (y', \psi(y_r, j))$ in the first $r - 1$ coordinates. Otherwise, since $(x', x_r) \sim (y', y_r)$ in $S$, we have $x_r \sim y_r$. Moreover, $(x_r, i) \neq (y_r, j)$: if $x' = y'$ then $x_r = y_r$ and $i \neq j$, whereas if $x' \neq y'$ and $x' \not\sim y'$ then $|x_r - y_r| = 1$, so $x_r \neq y_r$. By injectivity $\psi(x_r, i) \neq \psi(y_r, j)$ and by~(2) $\psi(x_r, i) \sim \psi(y_r, j)$, so these two points differ by $1$ in some coordinate, and hence $(x', \psi(x_r, i)) \sim (y', \psi(y_r, j))$.
\end{proof}

The main higher-arity construction of this section is the following two-parameter family of $1 \to (t+2)$ expansions of Davis~\cite{Dav26}.

\begin{proposition}\label{prop:psi-mt}
For every integer $t \ge 2$ and every integer $m \ge 1$, set
\[
  c = c(m, t) := \left\lfloor \frac{2tm - 1}{t - 1} \right\rfloor.
\]
Then there exists an $\bigl(m;\; m + t,\; 2m + 1,\; 2m + 3,\; \dots,\; 2m + 2t - 1,\; c\bigr)$-expansion.
\end{proposition}

In particular, $t = 2$ gives an $(m; m+2, 2m+1, 2m+3, 4m-1)$-expansion for every $m \ge 1$. At $m = 1$ this yields $B(3, 3, 5, 3)$, which up to permuting coordinates reproduces Zhu's sporadic $4$-dimensional good box $B(3, 3, 3, 5)$ directly from $B(1)$; at $m = 2$ it gives a $(2; 4, 5, 7, 7)$-expansion and produces the $5$-dimensional good box $B(2, 4, 5, 7, 7)$ from $B(2, 2)$. The map in the proof below is the same as the map of Davis~\cite{Dav26}; see Section~1 for Davis's maximality result on $c(m, t)$.

\begin{proof}[Proof of Proposition~\ref{prop:psi-mt}]
Index $[2^{t+1}]$ by pairs $(b, \varepsilon) \in \{0, 1\}^t \times \{0, 1\}$, where $b = (b_0, \dots, b_{t-1})$. Write the partial sums
\[
  B_j := \sum_{i = 0}^{j - 1} b_i \quad (0 \le j \le t), \qquad B := B_t = \sum_{i = 0}^{t - 1} b_i,
\]
so $B_0 = 0$ and $0 \le B_j \le j$. Since $t \ge 2$ and $m \ge 1$, $(2tm - 1)/(t - 1) = 2m + (2m - 1)/(t - 1) > 2m \ge 2$, hence $c \ge 2$. For $s \in [2m]$ and $(b, \varepsilon) \in \{0, 1\}^t \times \{0, 1\}$, set
\[
  y(s, b) := s + 2B, \qquad z_j(s, b) := 2(s + 2B_j) - b_j \quad (0 \le j \le t - 1),
\]
\[
  N(s, B) := ts + t - 2 - B, \qquad w(s, B) := \min\!\left(c,\; \max\!\left(1,\; \left\lfloor \frac{N(s, B)}{t - 1} \right\rfloor \right)\right),
\]
and define $\psi(s, b, \varepsilon) \in \Z^{t+2}$ (with coordinates indexed $0, 1, \dots, t + 1$) by
\[
  \psi(s, b, 0) := (y,\; z_0,\; \dots,\; z_{t-1},\; 2w), \qquad
  \psi(s, b, 1) := (y,\; z_0 + 2,\; \dots,\; z_{t-1} + 2,\; 2w - 1).
\]
Put $B' := B(m + t, 2m + 1, 2m + 3, \dots, 2m + 2t - 1, c)$. We verify all properties of Definition~\ref{def:1tok}.

\smallskip
\noindent\emph{1.\ Range.}
In coordinate $0$, because $1 \le s \le 2m$ and $0 \le B \le t$, we have $1 \le y \le 2(m + t)$. In coordinate $j + 1$ ($0 \le j \le t - 1$), since $1 \le s \le 2m$, $0 \le B_j \le j$, and $b_j \in \{0, 1\}$, we have $1 = 2(1 + 0) - 1 \le z_j \le 2(2m + 2j) = 4m + 4j$, so both $z_j$ and $z_j + 2$ lie in $[1, 2(2m + 2j + 1)]$. In coordinate $t + 1$, because $1 \le w \le c$, both $2w$ and $2w - 1$ lie in $[1, 2c]$.

\smallskip
\noindent\emph{2.\ Injectivity.}
Given $(u_0, u_1, \dots, u_{t+1}) = \psi(s, b, \varepsilon)$, the bit $\varepsilon = u_{t+1} \bmod 2$ is determined by parity. For each $0 \le j \le t - 1$, $u_{j+1} = z_j + 2\varepsilon \equiv b_j \pmod 2$ uniquely determines $b_j$. Then $B = \sum b_j$ is determined, and $s = u_0 - 2B$ is uniquely determined.

\smallskip
\noindent\emph{3.\ Boundary preservation.}
Suppose $s \in \{1, 2m\}$.
\begin{itemize}[leftmargin=1.5em]
  \item For $s = 1, \varepsilon = 0$: if $B = 0$ then $y = 1$; if $B \ge 1$, let $j$ be the smallest index with $b_j = 1$, so $B_j = 0$ and $z_j = 2(1 + 0) - 1 = 1$.
  \item For $s = 1, \varepsilon = 1$: if $B = 0$ then $y = 1$; if $B \ge 1$ then $N(1, B) = 2t - 2 - B \le 2t - 3 < 2(t - 1)$, so $\lfloor N(1, B)/(t - 1) \rfloor \le 1$, hence $w(1, B) = 1$ and $2w - 1 = 1$.
  \item For $s = 2m, \varepsilon = 1$: if $B = t$ then $y = 2(m + t)$; if $B \le t - 1$, let $j$ be the smallest index with $b_j = 0$, so $B_j = j$ and $z_j + 2 = 2(2m + 2j) + 2 = 2(2m + 2j + 1)$.
  \item For $s = 2m, \varepsilon = 0$: if $B = t$ then $y = 2(m + t)$; if $B \le t - 1$ then $N(2m, B) = 2tm + t - 2 - B \ge 2tm - 1$, so $\lfloor N(2m, B)/(t - 1) \rfloor \ge c$, hence $w(2m, B) = c$ and $2w = 2c$.
\end{itemize}

\smallskip
\noindent\emph{4.\ Pairwise separation.}
Let $(s, b, \varepsilon) \neq (s', b', \varepsilon')$ with $|s - s'| \le 1$. Write $y, z_j, w, B_j, B$ for $(s, b)$ and $y', z'_j, w', B'_j, B'$ for $(s', b')$, and define the walk $\Delta_r := B'_r - B_r$ for $0 \le r \le t$, so $\Delta_0 = 0$, $\Delta_t = B' - B$, and $\Delta_{r+1} - \Delta_r = b'_r - b_r \in \{-1, 0, +1\}$. Then
\[
  y' - y = (s' - s) + 2\Delta_t, \qquad z'_j - z_j = 2(s' - s) + 4\Delta_j - (b'_j - b_j).
\]

\emph{Case A ($\varepsilon = \varepsilon'$):} By symmetry assume $s' - s \in \{0, 1\}$. If $s' = s$, then $b' \neq b$; at the smallest index $j$ with $b'_j \neq b_j$ we have $\Delta_j = 0$ and $|z'_j - z_j| = 1$. Suppose now that $s' = s + 1$. If $\Delta_t \in \{0, -1\}$, then $y' - y = 1 + 2\Delta_t \in \{+1, -1\}$. Otherwise, since $\Delta_0 = 0$ and $\Delta$ changes by at most $1$ at each step, consider the first index $j$ at which $\Delta$ exits $\{0, -1\}$: either $\Delta_j = 0$ and $b'_j - b_j = +1$, so $z'_j - z_j = +1$, or $\Delta_j = -1$ and $b'_j - b_j = -1$, so $z'_j - z_j = -1$.

\emph{Case B ($\varepsilon \neq \varepsilon'$):} Without loss of generality $\varepsilon = 0$ and $\varepsilon' = 1$. The coordinate differences of $\psi(s', b', 1) - \psi(s, b, 0)$ are $y' - y = (s' - s) + 2\Delta_t$ in coordinate~$0$, $(z'_j + 2) - z_j = 2(s' - s) + 2 + 4\Delta_j - (b'_j - b_j)$ in coordinate~$j + 1$, and $(2w' - 1) - 2w = 2(w' - w) - 1$ in coordinate~$t + 1$, which has absolute value $1$ if and only if $w' - w \in \{0, 1\}$. Because clamping to $[1, c]$ is nondecreasing and $1$-Lipschitz on $\Z$, whenever $0 \le N' - N \le t - 1$ we have $0 \le \lfloor N'/(t - 1) \rfloor - \lfloor N/(t - 1) \rfloor \le 1$, and thus $w' - w \in \{0, 1\}$.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Subcase B1 ($s' = s$):} If $b' = b$ then $w' = w$, so the points are separated in coordinate~$t + 1$. Otherwise coordinate~$j + 1$ has difference $2 + 4\Delta_j - (b'_j - b_j)$. If $\Delta$ leaves $\{0, -1\}$, then at the first exit step $j$ either $\Delta_j = 0$ and $b'_j - b_j = +1$, so coordinate~$j + 1$ differs by $+1$, or $\Delta_j = -1$ and $b'_j - b_j = -1$, so coordinate~$j + 1$ differs by $-1$. Otherwise $\Delta_t \in \{0, -1\}$, so $B - B' \in \{0, 1\}$ and $0 \le N(s, B') - N(s, B) = B - B' \le 1 \le t - 1$; hence $w' - w \in \{0, 1\}$.
  \item \emph{Subcase B2 ($s' = s - 1$):} Coordinate~$j + 1$ has difference $4\Delta_j - (b'_j - b_j)$. If $\Delta$ ever leaves $\{0\}$, then at the first exit step $j$ we have $\Delta_j = 0$ and $b'_j - b_j = \pm 1$, so coordinate~$j + 1$ differs by $\mp 1$. Otherwise $\Delta_t = 0$, and hence $y' - y = -1$ in coordinate~$0$.
  \item \emph{Subcase B3 ($s' = s + 1$):} Coordinate~$j + 1$ has difference $4 + 4\Delta_j - (b'_j - b_j)$. If $\Delta_t \in \{0, -1\}$, then $y' - y = 1 + 2\Delta_t \in \{+1, -1\}$ in coordinate~$0$. If $\Delta_t \le -2$, then at the first step $j$ from $-1$ to $-2$ we have $\Delta_j = -1$ and $b'_j - b_j = -1$, so coordinate~$j + 1$ differs by $+1$. Otherwise $1 \le \Delta_t = B' - B \le t$, so $N(s + 1, B') - N(s, B) = t - (B' - B) \in \{0, 1, \dots, t - 1\}$; therefore $w' - w \in \{0, 1\}$ in coordinate~$t + 1$.
\end{itemize}
In all cases $\psi(s, b, \varepsilon) \sim \psi(s', b', \varepsilon')$.
\end{proof}

For each integer $n \ge 1$, define $g_n : \Z_{\ge 1} \to \Z_{\ge 1}$ by $g_n(a) := 1$ for $a \ge n$, and for $1 \le a < n$,
\[
  g_n(a) := \min\!\left( g_n(a + 1) + g_n(2a),\; \min_{t \ge 2} \left( g_n(a + t) + \sum_{j = 0}^{t - 1} g_n(2a + 2j + 1) + g_n(c(a, t)) \right) \right),
\]
and let $g_n^{(2)}(a)$ denote the restriction to $t = 2$ alone, so $g_n(a) \le g_n^{(2)}(a) \le f_n(a)$. By downward induction from $a \ge n$ to $a = 1$, $g_n$ is nonincreasing, because replacing $a$ by $a + 1$ increases every argument in every branch ($c(a, t) \le c(a + 1, t)$). Moreover, for $t \ge \max(2, n - a)$, we have $g_n(a + t) = 1$, $c(a, t)$ is nonincreasing in $t$ (so $g_n(c(a, t))$ is nondecreasing), and incrementing $t$ adds a positive term $g_n(2a + 2t + 1) \ge 1$; hence the inner minimum is always attained at some $2 \le t \le \max(2, n - a)$.

\begin{theorem}\label{thm:zhu-main}
Let $n \ge 1$ and $d_n := g_n(1)$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item The box $B(n^{d_n})$ is good. Consequently, $\alpha(\overline{C_{2n+1}}^{\boxtimes d_n}) \ge 2^{d_n} + 1$, $\Theta(\overline{C_{2n+1}}) \ge (2^{d_n} + 1)^{1/d_n}$, and for every $n \ge 2$, $R_{\homr}^{d_n}(C_{2n-1}) \ge 2^{d_n} + 2$.
  \item For $n = 7$ ($d_7 = 18 < 20 = r_7$) and for every $n \ge 9$, $d_n \le g_n^{(2)}(1) < r_n$.
  \item For every $n \ge 26$,
  \[
    d_n \le g_n^{(2)}(1) \le \left(1 - \frac{692}{117507}\right) r_n < 0.9942\, r_n.
  \]
  \item For every $n \ge 121$, $g_n^{(2)}(1) < \frac{9}{10} r_n$; and for every $n \ge 3000$,
  \[
    d_n \le g_n^{(2)}(1) \le \frac{9374870000731}{10610272491227}\, r_n < 0.8836\, r_n.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Downward induction on $a$ from $a \ge n$ to $a = 1$ shows that whenever $B(n_1, \dots, n_r, a)$ is good, so is $B(n_1, \dots, n_r, n^{g_n(a)})$. For $a \ge n$ this follows from downward closure. For $a < n$ we apply either Zhu's $(a; a+1, 2a)$-expansion or Proposition~\ref{prop:psi-mt} via Lemma~\ref{lem:comp}; every resulting side exceeds $a$, since $c(a, t) \ge 2a > a$, so the induction hypothesis applies to each resulting coordinate. Starting from $B(1)$, which has skeleton $\{1, 2\}$, we obtain that $B(n^{d_n})$ is good.

(2) Since $g_n^{(2)} \le f_n$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{$n = 7$ and $n \ge 13$:} If we apply the $t = 2$ expansion at $m = 2$ inside $g_n^{(2)}(1) \le 2 g_n^{(2)}(2)$, we obtain $g_n^{(2)}(1) \le 2(f_n(4) + f_n(5) + 2f_n(7))$. Comparing this with $r_n = 2f_n(2) = 2(f_n(4) + f_n(6) + f_n(5) + f_n(8))$ yields
  \[
    r_n - g_n^{(2)}(1) \ge 2\bigl(f_n(6) + f_n(8) - 2f_n(7)\bigr).
  \]
  At $n = 7$, this equals $2(2 + 1 - 2) = 2$, so $d_7 \le 18 < 20 = r_7$. For $n \ge 13$, $f_n(6) - f_n(7) = f_n(12)$ and $f_n(7) - f_n(8) = f_n(14)$, so
  \begin{equation}\label{eq:rn-diff}
    r_n - g_n^{(2)}(1) \ge 2\bigl(f_n(12) - f_n(14)\bigr),
  \end{equation}
  which equals $2(2 - 1) = 2$ at $n = 13$ and $2(f_n(24) + f_n(26)) \ge 4$ for $n \ge 14$.
  \item \emph{$n \in \{9, 10, 11\}$:} We start from $g_n^{(2)}(1) \le 2(g_n^{(2)}(3) + g_n^{(2)}(4))$ and apply the $t = 2$ expansion at $m = 3$. Subtracting from $f_n(3) = f_n(5) + f_n(8) + f_n(7) + f_n(12)$ yields $r_n - g_n^{(2)}(1) \ge 2(f_n(8) + f_n(12) - f_n(9) - f_n(11))$, which equals $2$ for $n = 9, 10, 11$.
  \item \emph{$n = 12$:} Since $r_{12} = 4 f_{12}(4) + 2 f_{12}(6)$, we apply the $t = 2$ expansion at $m = 4$ to all four copies of $4$, reducing the count by $(f_{12}(10) + f_{12}(16)) - (f_{12}(11) + f_{12}(15)) = (3 + 1) - (2 + 1) = 1$ per copy. Thus $r_{12} - g_{12}^{(2)}(1) \ge 4$, and therefore $d_{12} \le 70 < 74 = r_{12}$.
\end{itemize}

(3) For any $M \ge 1$ and $n \ge M$, the binary expansion tree of $f_M(1)$ has $r_M$ leaves $\ell \ge M$. Since $f_n$ is nonincreasing, evaluating $f_n$ at those leaves gives $r_n = \sum_\ell f_n(\ell) \le r_M f_n(M)$. If we apply this bound at $M = 24$ ($r_{24} = 598$) and $M = 26$ ($r_{26} = 786$) in~\eqref{eq:rn-diff}, we obtain for every $n \ge 26$
\[
  r_n - g_n^{(2)}(1) \ge 2\bigl(f_n(24) + f_n(26)\bigr) \ge \left(\frac{2}{598} + \frac{2}{786}\right) r_n = \frac{692}{117507}\, r_n.
\]

(4) Fix $M \ge 2$ and any finite expansion policy on $[1, M-1]$ choosing at each $a < M$ either $(a+1, 2a)$ or, when $a \le M/4$, the $t = 2$ rule $(a+2, 2a+1, 2a+3, 4a-1)$. Every child of a node $a < M$ is at most $K_{\max} \le 2M - 2$, so expanding $1$ to leaves $\ell \ge M$ yields nonnegative integer leaf multiplicities $A_M(\ell)$ for Zhu's tree and $B_M(\ell)$ for our policy, both supported on $[M, K_{\max}]$. For all $n \ge M$, we have $r_n = \sum_{\ell=M}^{K_{\max}} A_M(\ell) f_n(\ell)$ and $g_n^{(2)}(1) \le \sum_{\ell=M}^{K_{\max}} B_M(\ell) f_n(\ell)$. Set $S_A(K) := \sum_{\ell=M}^K A_M(\ell)$ and $S_B(K) := \sum_{\ell=M}^K B_M(\ell)$. By Abel summation, for any $\lambda > 0$,
\begin{align*}
  \lambda r_n - g_n^{(2)}(1)
  &\ge \bigl(\lambda S_A(K_{\max}) - S_B(K_{\max})\bigr) f_n(K_{\max}) \\
  &\quad + \sum_{K=M}^{K_{\max}-1} \bigl(\lambda S_A(K) - S_B(K)\bigr)\bigl(f_n(K) - f_n(K+1)\bigr).
\end{align*}
Since $f_n > 0$ is nonincreasing and $S_A(M) \ge 1$ (because $M \ge 2$ is reached along $1 \to 2 \to \dots \to M$), the choice $\lambda_M := \max_{M \le K \le K_{\max}} S_B(K)/S_A(K)$ certifies $g_n^{(2)}(1) \le \lambda_M r_n$ for all $n \ge M$. For each $a \le M/4$, we choose the $t = 2$ rule if it strictly minimizes the $g_{2M}^{(2)}$ recurrence and $(a+1, 2a)$ otherwise. An exact rational evaluation of $\lambda_M$ gives $\lambda_{400} = 15907659/17717387 < 9/10$ and $\lambda_{3000} = 9374870000731/10610272491227 < 0.8836$. For $121 \le n \le 500$ we verify $g_n^{(2)}(1) < \frac{9}{10} r_n$ directly by dynamic programming; at $n = 120$ the ratio is $0.900151$.
\end{proof}

Write $e(k) := (2^k + 1)^{1/k} - 2$ for the capacity excess over $2$ of a $k$-dimensional good box. Reducing the dimension by a constant fraction produces a doubly exponential gain in the excess.

\begin{corollary}\label{cor:zhu-excess}
For all integers $2 \le d < r$, we have $e(d)/e(r) > 2^{r - d}$. Consequently, for $n = 7$ and every $n \ge 9$,
\[
  \frac{\Theta(\overline{C_{2n+1}}) - 2}{(2^{r_n} + 1)^{1/r_n} - 2} > 2^{r_n - d_n},
\]
which exceeds $2^{r_n/170}$ for all $n \ge 26$ (by Theorem~\ref{thm:zhu-main}(3)), and exceeds $2^{0.116\, r_n} = 2^{\exp(\Omega((\log n)^2))}$ for all $n \ge 3000$.
\end{corollary}

\begin{proof}
Set $x_k := 2^{-k}$, so $e(k) = 2((1 + x_k)^{1/k} - 1)$. By Bernoulli's inequality for $r \ge 3$, $(1 + x_r/r)^r > 1 + x_r$, so $e(r) < 2^{1-r}/r$. For $d \ge 2$, let $y := (x_d/d)(1 - x_d)$ and $u := dy = x_d(1 - x_d) \in (0, 1/4)$. Then
\[
  (1 + y)^d \le e^u = 1 + u + \sum_{j = 2}^{\infty} \frac{u^j}{j!} \le 1 + u + \frac{u^2}{2(1 - u/3)} < 1 + u + u^2 < 1 + (x_d - x_d^2) + x_d^2 = 1 + x_d,
\]
since $2(1 - u/3) > 11/6 > 1$. Hence $e(d) > (2^{1-d}/d)(1 - 2^{-d})$. Using $r \ge d + 1$ and $2^d > d + 1$ for $d \ge 2$, we obtain
\[
  \frac{e(d)}{e(r)} > \frac{r}{d}(1 - 2^{-d}) 2^{r-d} \ge \left(1 + \frac{2^d - d - 1}{d\, 2^d}\right) 2^{r-d} > 2^{r-d}.
\]
Since $d_n \ge 2$ for $n \ge 2$, we have $692/117507 > 1/170$, $1 - 0.8836 > 0.116$, and $\log r_n \sim (\log n)^2/(2\log 2)$~\cite{Mah40}; Theorem~\ref{thm:zhu-main} completes the proof.
\end{proof}

As Table~\ref{tab:zhu} illustrates, even modest dimension savings amplify the capacity excess rapidly: reducing the dimension by $26$ coordinates at $n = 19$ multiplies the excess over Zhu's bound by $7.39 \times 10^7$, and by $n = 100$ the gain exceeds $2^{21034}$.

\begin{table}[ht]
\centering
\caption{Selected values of Zhu's dimension $r_n$, the reduced dimension $d_n = g_n(1)$, the difference $r_n - d_n$, the ratio $d_n/r_n$, and the excess ratio $e(d_n)/e(r_n)$ for $\Theta(\overline{C_{2n+1}})$.}
\label{tab:zhu}
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
$n$ & Graph & $r_n$ & $d_n$ & $r_n - d_n$ & $d_n / r_n$ & $e(d_n)/e(r_n)$ \\
\midrule
7 & $\overline{C_{15}}$ & 20 & 18 & 2 & 0.9000 & $4.44$ \\
9 & $\overline{C_{19}}$ & 36 & 34 & 2 & 0.9444 & $4.24$ \\
10 & $\overline{C_{21}}$ & 46 & 44 & 2 & 0.9565 & $4.18$ \\
11 & $\overline{C_{23}}$ & 60 & 56 & 4 & 0.9333 & $17.14$ \\
12 & $\overline{C_{25}}$ & 74 & 70 & 4 & 0.9459 & $16.91$ \\
13 & $\overline{C_{27}}$ & 94 & 88 & 6 & 0.9362 & $68.36$ \\
14 & $\overline{C_{29}}$ & 114 & 106 & 8 & 0.9298 & $275.32$ \\
15 & $\overline{C_{31}}$ & 140 & 130 & 10 & 0.9286 & $1102.77$ \\
19 & $\overline{C_{39}}$ & 284 & 258 & 26 & 0.9085 & $7.39 \times 10^7$ \\
100 & $\overline{C_{201}}$ & 195,830 & 174,796 & 21,034 & 0.8926 & $> 2^{21034}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}\label{rem:zhu-limits}
Downward induction shows that $g_n(a) \ge f_{n+1}(a + 1)$ for all $a \ge 1$. For $a \ge n$ both sides equal $1$. For $1 \le a < n$, we have $g_n(a+1) + g_n(2a) \ge f_{n+1}(a+2) + f_{n+1}(2a+2) = f_{n+1}(a+1)$, and for $t \ge 2$,
\[
  g_n(a+t) + \sum_{j=0}^{t-1} g_n(2a+2j+1) + g_n(c(a,t))
  \ge f_{n+1}(a+t+1) + \sum_{j=0}^{t-1} f_{n+1}(2a+2j+2)
  \ge f_{n+1}(a+1),
\]
since $f_{n+1}(x+1) + f_{n+1}(2x) \ge f_{n+1}(x)$ for all $x \ge 1$. Hence $d_n \ge f_{n+1}(2) = r_{n+1}/2 > r_n/2$ for all $n \ge 2$. Furthermore, within the shift ansatz $(y, z + 2\varepsilon, 2w - \varepsilon)$ of Proposition~\ref{prop:psi-mt}, testing the vectors $b^{(B)} = (1^B, 0^{t-B})$ forces $w(s + 1, b^{(B+1)}) \le w(s, b^{(B)}) + 1$, $w(s + 1, b^{(t)}) \ge w(s, b^{(0)})$, $w(s, b^{(0)}) \le w(s, b^{(1)}) + 1$ for all $s$, $w(1, b^{(1)}) = 1$ (hence $w(1, b^{(0)}) \le 2$), and $w(2m, b^{(0)}) = c$. Chaining yields $w(s + t - 1, b^{(0)}) \le w(s, b^{(0)}) + t$ for $s + t \le 2m$, and $w(s, b^{(0)}) \le w(s, b^{(1)}) + 1 \le w(s - 1, b^{(0)}) + 2$ closes the remaining at most $t - 1$ steps to $s = 2m$. Thus the asymptotic slope $2t/(t - 1)$ of $c(m, t)$ is tight; the result of Davis~\cite{Dav26} quoted after Proposition~\ref{prop:psi-mt} gives more.
\end{remark}

\section{Bracelet lifting and monotonicity on circle and fraction graphs}
\label{sec:frac}

By definition of the strong product, $\alpha(G_1 \boxtimes \cdots \boxtimes G_d) \ge N$ holds if and only if there exist maps $f_i : V(K_N) \to V(G_i)$ ($i \in [d]$) such that every edge $uv \in E(K_N)$ satisfies $f_i(u) f_i(v) \in E(\overline{G_i})$ for at least one $i \in [d]$; equivalently, $E(K_N)$ can be $d$-colored so that color class $i$ admits a graph homomorphism into $\overline{G_i}$.

\begin{definition}[Bracelet graphs~\cite{LX26}]\label{def:bracelet}
For integers $M \ge 2$ and $n \ge 1$, the \emph{bracelet graph} $B_{M, n}$ has vertex set
\[
  V(B_{M, n}) := \{0\} \;\cup\; \{(2t, 0) : t \in [n]\} \;\cup\; \{(2t - 1, \ell) : t \in [n],\; \ell \in [M - 1]\}
\]
of size $Mn + 1$, where distinct vertices are adjacent if and only if:
\begin{itemize}[leftmargin=1.5em]
  \item one is $0$ and the other is $(1, \ell)$ ($\ell \in [M - 1]$) or $(2n, 0)$; or
  \item they are $(s_1, \ell_1)$ and $(s_2, \ell_2)$ with $|s_1 - s_2| = 1$; or
  \item they are $(s, \ell_1)$ and $(s, \ell_2)$ with $s \in \{1, 3, \dots, 2n - 1\}$ odd and $\ell_1 \neq \ell_2$.
\end{itemize}
\end{definition}

Thus $B_{M, n}$ is obtained from $C_{2n+1}$ by replacing each odd vertex $2t - 1$ by a clique $K_{M-1}$ (a ``big bead''), leaving the even vertices $0, 2, \dots, 2n$ as single vertices (``little beads''). For $M = 2$, $B_{2, n} \cong C_{2n+1}$.

\begin{lemma}[Bracelet lifting]\label{lem:bracelet-lift}
Let $n_1, \dots, n_d \ge 1$ be integers such that the box $B(n_1, \dots, n_d)$ is good. Then for every integer $M \ge 2$, the complete graph $K_{M^d + 1}$ admits a $d$-edge-coloring whose $i$-th color class ($i \in [d]$) admits a graph homomorphism $\varphi_i$ into $B_{M, n_i}$ sending a distinguished root vertex $O$ (and no other vertex) to $0 \in V(B_{M, n_i})$. In particular,
\[
  \alpha\!\left(\overline{B_{M, n_1}} \boxtimes \cdots \boxtimes \overline{B_{M, n_d}}\right) \ge M^d + 1.
\]
\end{lemma}

\begin{proof}
Let $S = \{s(p) : p \in \{0, 1\}^d\} \subseteq \partial B(n_1, \dots, n_d)$ be a skeleton, indexed so that $s(p)_i \equiv p_i \pmod 2$. Identify $V(K_{M^d+1}) = \{O\} \cup \{0, 1, \dots, M-1\}^d$ with $O \notin \{0, \dots, M-1\}^d$. Define $\pi : \{0, \dots, M-1\}^d \to \{0, 1\}^d$ coordinatewise by $\pi(c)_i := 0$ if $c_i = 0$ and $\pi(c)_i := 1$ if $c_i \in [M-1]$, and set
\[
  \varphi_i(O) := 0, \qquad \varphi_i(c) := \bigl(s(\pi(c))_i,\; c_i\bigr) \quad \text{for } c \in \{0, \dots, M-1\}^d.
\]
When $c_i = 0$ the coordinate $s(\pi(c))_i$ is even, and when $c_i \in [M-1]$ it is odd; hence $\varphi_i$ maps into $V(B_{M, n_i})$ and $\varphi_i^{-1}(0) = \{O\}$. Every distinct pair $\{u, v\}$ in $V(K_{M^d+1})$ maps to an edge of $B_{M, n_i}$ for some $i \in [d]$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item For $\{O, c\}$: since $s(\pi(c)) \in \partial B(n_1, \dots, n_d)$, some $i$ satisfies $s(\pi(c))_i \in \{1, 2n_i\}$, so $\varphi_i(c)$ is adjacent to $0$ in $B_{M, n_i}$.
  \item For $\{c, c'\}$ with $\pi(c) \neq \pi(c')$: since $S$ is a skeleton, some $i$ satisfies $|s(\pi(c))_i - s(\pi(c'))_i| = 1$, so $\varphi_i(c)\varphi_i(c') \in E(B_{M, n_i})$.
  \item For $\{c, c'\}$ with $\pi(c) = \pi(c')$ and $c \neq c'$: choose $i$ with $c_i \neq c'_i$. Since $\pi(c)_i = \pi(c')_i$, both $c_i$ and $c'_i$ lie in $[M-1]$, so $s(\pi(c))_i = s(\pi(c'))_i$ is odd and $\varphi_i(c), \varphi_i(c')$ are distinct vertices of the same big bead $K_{M-1}$.
\end{enumerate}
Coloring each edge $uv \in E(K_{M^d+1})$ by the least $i \in [d]$ with $\varphi_i(u)\varphi_i(v) \in E(B_{M, n_i})$ yields the desired coloring, and $v \mapsto (\varphi_1(v), \dots, \varphi_d(v))$ defines an independent set of size $M^d + 1$ in $\overline{B_{M, n_1}} \boxtimes \cdots \boxtimes \overline{B_{M, n_d}}$.
\end{proof}

\begin{remark}\label{rem:lx}
Let $L_r(d)$ denote the smallest integer $L$ such that every $d$-edge-coloring of $K_{r^d+1}$ contains a monochromatic subgraph $H$ with $\chi(H) \ge r + 1$ and $\diam(H) \le L$~\cite{LX26}. Removing any single bead from $B_{r, n}$ breaks the bead cycle $C_{2n+1}$ into a linear path of beads, which is a chordal graph of clique number at most $r$, hence $r$-colorable. Thus any $(r+1)$-chromatic subgraph $H$ of a blowup of $B_{r, n}$ has a connected component $H_0$ with $\chi(H_0) \ge r+1$ that intersects all $2n+1$ beads. Hence $\diam(H) \ge \diam(H_0) \ge \diam(C_{2n+1}) = n$ when $H$ is connected, while $\diam(H) = \infty \ge n$ when $H$ is disconnected. By Lemma~\ref{lem:bracelet-lift}, any good box $B(n^d)$ gives $L_r(d) \ge n$ on $K_{r^d+1}$ for every $r \ge 2$ simultaneously. This recovers~\cite[Section~4]{LX26}, and the saving in colors from Theorem~\ref{thm:zhu-main}(4) carries over.
\end{remark}

Equip $\T^m$ with the translation-invariant $L_\infty$ metric $d_\infty(u, v) := \max_{1 \le r \le m} d_{\T}(u_r, v_r) \in [0, 1/2]$. Distinct $u, v \in \T^m$ are non-adjacent in $(E_x^{\mathrm{o}})^{\boxtimes m}$ (resp.\ $(E_x^{\mathrm{c}})^{\boxtimes m}$) if and only if $d_\infty(u, v) \ge 1/x$ (resp.\ $d_\infty(u, v) > 1/x$).

\begin{lemma}[Bracelet embedding on the torus]\label{lem:torus-emb}
Let $x' > x \ge 2$ be real numbers, let $m \ge 1$, and let $I = \{v_0, v_1, \dots, v_{M-1}\} \subseteq \T^m$ be an independent set of size $M \ge 2$ in $(E_x^{\mathrm{o}})^{\boxtimes m}$. Set $\varepsilon := 1/x - 1/x' > 0$ and $\Delta_0 := d_\infty(v_0, v_1) \in [1/x, 1/2]$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item For every integer $n \ge \lceil \Delta_0 / \varepsilon \rceil$, there is a graph homomorphism $\psi : B_{M, n} \to \overline{(E_{x'}^{\mathrm{o}})^{\boxtimes m}}$.
  \item For every integer $n \ge \lfloor \Delta_0 / \varepsilon \rfloor + 1$ (equivalently $n > \Delta_0 / \varepsilon$), the same map $\psi$ is a graph homomorphism $\psi : B_{M, n} \to \overline{(E_{x'}^{\mathrm{c}})^{\boxtimes m}}$.
  \item If $x = a/b$ and $x' = p/q$ are rational and $I \subseteq (\Z_a/a)^m$ arises from an independent set of size $M$ in $E_{a/b}^{\boxtimes m}$, then for every $n \ge \lceil \Delta_0 / \varepsilon \rceil$ there is a graph homomorphism $\widetilde{\psi} : B_{M, n} \to \overline{E_{p/q}^{\boxtimes m}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a lift $\Delta \in [-1/2, 1/2]^m$ of $v_1 - v_0 \in \T^m$, so $\|\Delta\|_\infty = \Delta_0 \le 1/2$. For any integer $n \ge 1$, define $\psi : V(B_{M, n}) \to \T^m$ by
\[
  \psi(0) := v_0, \qquad \psi((2t, 0)) := v_0 + \frac{t}{n}\Delta \pmod{\Z^m} \quad (t \in [n]),
\]
\[
  \psi((2t - 1, \ell)) := v_\ell + \frac{t - 1}{n}\Delta \pmod{\Z^m} \quad (t \in [n],\; \ell \in [M - 1]).
\]
Observe that $\psi((2n, 0)) = v_0 + \Delta \equiv v_1 \pmod{\Z^m}$. We check every edge $uw \in E(B_{M, n})$:
\begin{itemize}[leftmargin=1.5em]
  \item For $\{0, (1, \ell)\}$, $\{0, (2n, 0)\}$, edges $\{(2t-1, \ell), (2t-1, \ell')\}$ within a big bead, and edges $\{(2t-2, 0), (2t-1, \ell)\}$ ($2 \le t \le n$) from a little bead to the big bead on its right, translation invariance gives $d_\infty(\psi(u), \psi(w)) = d_\infty(v_i, v_j) \ge 1/x > 1/x'$ for distinct $i, j$.
  \item For edges $\{(2t - 1, \ell), (2t, 0)\}$ ($1 \le t \le n$) from a big bead to the little bead on its right, translation invariance and the triangle inequality give
  \[
    d_\infty\!\left(v_\ell + \frac{t-1}{n}\Delta,\; v_0 + \frac{t}{n}\Delta\right)
    = d_\infty\!\left(v_\ell,\; v_0 + \frac{1}{n}\Delta\right)
    \ge d_\infty(v_\ell, v_0) - d_\infty\!\left(0, \frac{1}{n}\Delta\right)
    \ge \frac{1}{x} - \frac{\Delta_0}{n},
  \]
  since $|\Delta_r|/n \le 1/(2n) \le 1/2$ implies $d_{\T}(0, \Delta_r/n) = |\Delta_r|/n$.
\end{itemize}
If $n \ge \lceil \Delta_0/\varepsilon \rceil$, then $1/x - \Delta_0/n \ge 1/x'$, proving~(1); if $n > \Delta_0/\varepsilon$, then $1/x - \Delta_0/n > 1/x'$, proving~(2).

For~(3), when $I \subseteq (\Z_a/a)^m$, each $\Delta_r$ can be chosen in $[-1/2, 1/2] \cap \frac{1}{a}\Z$, so every coordinate of $\psi(u)$ lies in $\frac{1}{an}\Z/\Z$. Put $L := an$, $P := Lp$, and $Q := Lq$. Multiplying $\psi(u) \in [0, 1)^m$ by $P$ gives an integer map $\hat{\psi} : V(B_{M, n}) \to \Z_P^m$ with $\max_r d_P(\hat{\psi}(u)_r, \hat{\psi}(w)_r) = P \cdot d_\infty(\psi(u), \psi(w)) \ge Q$ on every edge. Define $\rho : \Z_P \to \Z_p$ by $\rho(y) := \lfloor y/L \rfloor$ for $0 \le y < Lp$. If $d_p(\rho(y), \rho(z)) \le q - 1$, write $y = Ly_1 + y_0$ and $z = Lz_1 + z_0$ with $0 \le y_0, z_0 < L$, and assume without loss of generality that $(y_1 - z_1) \bmod p = t \in \{0, \dots, q-1\}$. When $t = 0$ we have $|y - z| \le L - 1 < Q$, and when $1 \le t \le q - 1$ we have $(y - z) \bmod P = Lt + y_0 - z_0 \in [1, Q - 1]$; in both cases $d_P(y, z) < Q$. By contrapositive, $\widetilde{\psi} := \rho^{\times m} \circ \hat{\psi}$ maps $B_{M, n}$ homomorphically into $\overline{E_{p/q}^{\boxtimes m}}$.
\end{proof}

\begin{theorem}\label{thm:finite-power}
Let $x' > x \ge 2$ be real numbers, let $m \ge 1$, and let $M := \alpha((E_x^{\mathrm{o}})^{\boxtimes m})$ ($2^m \le M \le \lceil x \rceil^m < \infty$). Set $\varepsilon := 1/x - 1/x' > 0$, $n := \lceil 1/(2\varepsilon) \rceil$, and $n_{\mathrm{c}} := \lfloor 1/(2\varepsilon) \rfloor + 1$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item For every good box $B(n^D)$, $\alpha((E_{x'}^{\mathrm{o}})^{\boxtimes mD}) \ge M^D + 1$ and $\Theta(E_{x'}^{\mathrm{o}}) \ge (M^D + 1)^{1/(mD)} > M^{1/m}$. If $x' = p/q \in \Q$, then also $\alpha(E_{p/q}^{\boxtimes mD}) \ge M^D + 1$ and $\Theta(E_{p/q}) \ge (M^D + 1)^{1/(mD)} > M^{1/m}$.
  \item For every good box $B(n_{\mathrm{c}}^D)$, $\alpha((E_{x'}^{\mathrm{c}})^{\boxtimes mD}) \ge M^D + 1$ and $\Theta(E_{x'}^{\mathrm{c}}) \ge (M^D + 1)^{1/(mD)} > M^{1/m}$.
\end{enumerate}
In particular, $D$ may be taken as $d_n$ in~(1) and $d_{n_{\mathrm{c}}}$ in~(2) by Theorem~\ref{thm:zhu-main}.
\end{theorem}

\begin{proof}
Since $\{0, 1/2\}$ is independent in $E_x^{\mathrm{o}}$, we have $M \ge 2^m \ge 2$. Conversely, $E_x^{\mathrm{o}}$ is covered by the $\lceil x \rceil$ half-open arcs $[j/\lceil x \rceil, (j+1)/\lceil x \rceil)$ ($0 \le j < \lceil x \rceil$) of length $1/\lceil x \rceil \le 1/x$. Distinct points in a half-open arc of length at most $1/x$ have circular distance strictly less than $1/x$, so each arc is a clique in $E_x^{\mathrm{o}}$, and hence $M \le \lceil x \rceil^m < \infty$. Let $I \subset \T^m$ have size $M$ in $(E_x^{\mathrm{o}})^{\boxtimes m}$. Since $\Delta_0 \le 1/2$, we have $n \ge \lceil \Delta_0/\varepsilon \rceil$ and $n_{\mathrm{c}} > \Delta_0/\varepsilon$. Composing the homomorphism $\psi$ of Lemma~\ref{lem:torus-emb} with the maps $\varphi_1, \dots, \varphi_D$ of Lemma~\ref{lem:bracelet-lift} gives $v \mapsto (\psi(\varphi_1(v)), \dots, \psi(\varphi_D(v)))$, an independent set of size $M^D + 1$ in $(E_{x'}^{\mathrm{o}})^{\boxtimes mD}$ (resp.\ $(E_{x'}^{\mathrm{c}})^{\boxtimes mD}$).

For rational $x' = p/q$, the map $\rho_p : \T \to \Z_p$ sending $t \in [0, 1)$ to $\lfloor pt \rfloor$ is a cohomomorphism $E_{p/q}^{\mathrm{o}} \to E_{p/q}$: assuming without loss of generality by symmetry of $s, t$ that $(\lfloor ps \rfloor - \lfloor pt \rfloor) \bmod p = r \in \{0, \dots, q-1\}$, we have $(ps - pt) \bmod p < r + 1 \le q$ when $r \ge 1$ and $|ps - pt| < 1 \le q$ when $r = 0$, so $d_{\T}(s, t) < q/p$. Hence $\alpha(E_{p/q}^{\boxtimes mD}) = \alpha((E_{p/q}^{\mathrm{o}})^{\boxtimes mD}) \ge M^D + 1$.
\end{proof}

\begin{corollary}\label{cor:strict-attained}
If $x \ge 2$ is a real number such that $\Theta(E_x^{\mathrm{o}})$ is attained at some finite power $m \ge 1$, then $\Theta(E_{x'}^{\mathrm{o}}) > \Theta(E_x^{\mathrm{o}})$ for every real $x' > x$. In particular, for every integer $k \ge 2$ ($\Theta(E_k) = k = \alpha(E_k)$) and for $a/b = 5/2$ ($\Theta(E_{5/2}) = \sqrt{5} = \alpha(C_5^{\boxtimes 2})^{1/2}$), we have $\Theta(E_{p/q}) > \Theta(E_{a/b})$ for every rational $p/q > a/b$; combined with right-continuity~\cite[Theorem~3.7]{dBBZ24}, this yields a sequence $p_j/q_j \searrow a/b$ along which $\Theta(E_{p_j/q_j})$ is strictly decreasing.
\end{corollary}

\begin{proof}
The strict inequality is immediate from Theorem~\ref{thm:finite-power}(1). Set $r_1 := a/b + 1$. Given $r_j > a/b$, we have $\Theta(E_{r_j}) > \Theta(E_{a/b})$, and right-continuity $\lim_{r \downarrow a/b} \Theta(E_r) = \Theta(E_{a/b})$ yields a rational $r_{j+1} \in (a/b, \min(r_j, a/b + 1/j))$ with $\Theta(E_{r_{j+1}}) < \Theta(E_{r_j})$.
\end{proof}

\begin{corollary}\label{cor:dichotomy}
If $y \mapsto \Theta(E_y^{\mathrm{o}})$ is constant on a non-degenerate interval $[x, x + \delta]$ ($\delta > 0$, $x \ge 2$), then for every $y \in [x, x + \delta)$, $\Theta(E_y^{\mathrm{o}})$ is not attained at any finite power.
\end{corollary}

\begin{proof}
Immediate contrapositive of Corollary~\ref{cor:strict-attained} applied to $y < x + \delta$.
\end{proof}

\begin{corollary}[Non-attainment for closed circle graphs]\label{cor:closed-nonattain}
For every real $x > 2$, $\Theta(E_x^{\mathrm{c}})$ is never attained at any finite power: for every $m \ge 1$, there exists $D \ge 1$ such that
\[
  \alpha\!\left((E_x^{\mathrm{c}})^{\boxtimes mD}\right) \ge \alpha\!\left((E_x^{\mathrm{c}})^{\boxtimes m}\right)^D + 1,
\]
and hence $\Theta(E_x^{\mathrm{c}}) > \alpha((E_x^{\mathrm{c}})^{\boxtimes m})^{1/m}$. This threshold is sharp: at $x = 2$, $E_2^{\mathrm{c}}$ is complete and $\Theta(E_2^{\mathrm{c}}) = 1 = \alpha(E_2^{\mathrm{c}})$.
\end{corollary}

\begin{proof}
Fix $x > 2$ and $m \ge 1$. Since $1/x < 1/2$, $\{0, 1/2\}$ is independent in $E_x^{\mathrm{c}}$, so $M := \alpha((E_x^{\mathrm{c}})^{\boxtimes m}) \ge 2^m \ge 2$; since $E(E_x^{\mathrm{o}}) \subseteq E(E_x^{\mathrm{c}})$, we have $M \le \lceil x \rceil^m < \infty$. Let $I \subset \T^m$ be an independent set of size $M$ in $(E_x^{\mathrm{c}})^{\boxtimes m}$. Because $I$ is finite and $d_\infty(u, v) > 1/x$ for all distinct $u, v \in I$, the minimum $\delta := \min_{u \neq v \in I} d_\infty(u, v)$ satisfies $1/x < \delta \le 1/2$. Set $y := 1/\delta \in [2, x)$; then $I$ is independent in $(E_y^{\mathrm{o}})^{\boxtimes m}$. Moreover, $y < x$ implies $E(E_x^{\mathrm{c}}) \subseteq E(E_y^{\mathrm{o}})$, so $M = |I| \le \alpha((E_y^{\mathrm{o}})^{\boxtimes m}) \le \alpha((E_x^{\mathrm{c}})^{\boxtimes m}) = M$. Applying Theorem~\ref{thm:finite-power}(2) to $(y, x)$ yields $\alpha((E_x^{\mathrm{c}})^{\boxtimes mD}) \ge M^D + 1$ for any good box $B(n_{\mathrm{c}}^D)$ with $n_{\mathrm{c}} = \lfloor 1/(2(\delta - 1/x)) \rfloor + 1$. At $x = 2$, no two points of $\T$ have distance $> 1/2$, so $E_2^{\mathrm{c}}$ is complete.
\end{proof}

Near $C_5$ ($a/b = 5/2$), Lemma~\ref{lem:torus-emb} applied to $E_{(5n+1)/(2n)}$ uses bracelet parameter $5n + 1$. Using a line generated by a cyclic subgroup reduces this parameter by a factor of $5$, and, since the dimension $d_n$ in Theorem~\ref{thm:zhu-main} grows super-polynomially in $n$, the dimension drops accordingly.

\begin{proposition}\label{prop:c5-line}
For every integer $n \ge 1$, the map $\sigma : \Z_{5n+1} \to \Z_{5n+1}^2$ given by $\sigma(s) := (sn, 2sn) \bmod (5n + 1)$ is a graph homomorphism from the fourth cycle power $C_{5n+1}^4$---and hence from $B_{5, n}$---into $\overline{E_{(5n+1)/(2n)}^{\boxtimes 2}}$. Consequently, for every good box $B(n^D)$,
\[
  \alpha\!\left(E_{(5n+1)/(2n)}^{\boxtimes 2D}\right) \ge 5^D + 1, \qquad
  \Theta(E_{(5n+1)/(2n)}) \ge (5^D + 1)^{1/(2D)} > \sqrt{5}.
\]
\end{proposition}

\begin{proof}
Set $p := 5n + 1$ and $q := 2n$. For each circular distance $d \in \{1, 2, 3, 4\}$, we check that $\max(d_p(dn, 0), d_p(2dn, 0)) \ge q$: for $d = 1$ we have $d_p(2n, 0) = 2n$; for $d = 2$ we have $d_p(2n, 0) = 2n$; for $d = 3$ we have $d_p(3n, 0) = 2n + 1$; and for $d = 4$ we have $d_p(8n, 0) = d_p(3n - 1, 0) = \min(3n - 1, 2n + 2) \ge 2n$ since $n \ge 1$. Identify $V(B_{5, n})$ with $\Z_{5n+1}$ via $0 \mapsto 0$, $(2t, 0) \mapsto 5t$, and $(2t - 1, \ell) \mapsto 5(t - 1) + \ell$ for $\ell \in [4]$; then every edge of $B_{5, n}$ has circular distance at most $4$ in $\Z_{5n+1}$, so $B_{5, n} \subseteq C_{5n+1}^4$. Applying Lemma~\ref{lem:bracelet-lift} with $M = 5$ concludes the proof.
\end{proof}

For instance, $B(2, 2)$, $B(3, 3, 3, 5)$, and $B(4^6)$ yield $\alpha(E_{11/4}^{\boxtimes 4}) \ge 26$, $\alpha(E_{8/3}^{\boxtimes 8}) = \alpha(E_{16/6}^{\boxtimes 8}) \ge 626$, and $\alpha(E_{21/8}^{\boxtimes 12}) \ge 15{,}626$ (so $\Theta(E_{21/8}) \ge 15626^{1/12} > \sqrt{5}$). For all $n \ge 1$, the dimension $D = d_n$ suffices, with $d_n < 0.8836\, b(2n-2)$ for $n \ge 3000$.

\section{\texorpdfstring{$k$}{k}-ary good boxes}
\label{sec:kary}

At integers $k \ge 3$, Theorem~\ref{thm:finite-power} yields $\alpha(E_{(kn+1)/n}^{\boxtimes D}) \ge k^D + 1$ with $D = \exp\!\bigl(\frac{(\log n)^2}{2\log 2}(1+o(1))\bigr)$, independent of $k$. We now generalize Zhu's good-box machinery to arbitrary arity $k \ge 2$, which reduces the exponent by a factor of $1/\log_2 k$.

\begin{definition}[$k$-ary good boxes]\label{def:kbox}
Fix an integer $k \ge 2$. For integers $n_1, \dots, n_d \ge 1$, define the \emph{$k$-ary box} $B_k(n_1, \dots, n_d) := [kn_1] \times \cdots \times [kn_d]$.
\begin{itemize}[leftmargin=1.5em]
  \item For $n \ge 1$, set $\partial_k[kn] := \{1, kn\} \cup \{x \in [kn] : 2 \le (x \bmod k) \le k - 1\}$ (with $x \bmod k \in \{0, \dots, k - 1\}$), and $\partial_k B_k(n_1, \dots, n_d) := \{x \in B_k(n_1, \dots, n_d) : \exists i \in [d],\; x_i \in \partial_k[kn_i]\}$.
  \item On $\Z_{\ge 1}$, write $x \sim_k y$ if $x = y$, or, with $a := \max(x, y) > \min(x, y) =: b$, either $a - b = 1$ or $2 \le ((a - b) \bmod k) \le k - 1$. On $B_k(n_1, \dots, n_d)$, write $x \sim_k y$ if $x = y$ or some coordinate $i$ has $x_i \neq y_i$ and $x_i \sim_k y_i$.
  \item $B_k(n_1, \dots, n_d)$ is \emph{$k$-good} if there exists a subset (a \emph{$k$-skeleton}) $S \subseteq \partial_k B_k(n_1, \dots, n_d)$ of cardinality $k^d$ such that $x \sim_k y$ for all $x, y \in S$.
\end{itemize}
\end{definition}

When $k = 2$, the set $\{2, \dots, k - 1\}$ is empty, and these definitions reduce to those of Section~\ref{sec:zhu}. For all $k \ge 2$, distinct integers congruent modulo $k$ are never $\sim_k$-related, so any $k$-skeleton of size $k^d$ contains exactly one point in each residue class of $\Z_k^d$.

\begin{lemma}\label{lem:kary-link}
For every $k \ge 2$ and $n_1, \dots, n_d \ge 1$, if $B_k(n_1, \dots, n_d)$ is $k$-good, then
\[
  \alpha\!\left(E_{(kn_1 + 1)/n_1} \boxtimes \cdots \boxtimes E_{(kn_d + 1)/n_d}\right) \ge k^d + 1.
\]
In particular, if $B_k(n^d)$ is $k$-good, then $\alpha(E_{(kn+1)/n}^{\boxtimes d}) \ge k^d + 1$ and $\Theta(E_{(kn+1)/n}) \ge (k^d + 1)^{1/d} > k$.
\end{lemma}

\begin{proof}
Fix $n \ge 1$, set $p := kn + 1$, and define the bijection $\iota_n : \{0, 1, \dots, kn\} \to \Z_p$ by $\iota_n(x) := (-nx) \bmod p$ (as $k(-n) \equiv 1 \pmod p$). Write any $z \in [kn]$ as $z = kq + r$ with $q \ge 0$ and $0 \le r \le k - 1$:
\begin{itemize}[leftmargin=1.5em]
  \item If $r = 0$, then $1 \le q \le n$ and $\iota_n(z) = q$, so $d_p(0, \iota_n(z)) = q \ge n$ holds if and only if $q = n$, that is, $z = kn$.
  \item If $r = 1$, then $0 \le q \le n - 1$ and $\iota_n(z) = (k - 1)n + 1 + q \in [(k - 1)n + 1, kn]$, so $d_p(0, \iota_n(z)) = n - q \ge n$ holds if and only if $q = 0$, that is, $z = 1$.
  \item If $2 \le r \le k - 1$, then $0 \le q \le n - 1$, and $u := (k - r)n + 1 + q$ satisfies $ku \equiv z \pmod p$ and $n + 1 \le u \le (k - 1)n < p - n$, so $d_p(0, \iota_n(z)) \ge n + 1 > n$ always holds.
\end{itemize}
Hence for $x \in [kn]$, $d_p(\iota_n(x), 0) \ge n$ holds if and only if $x \in \partial_k[kn]$, and for $1 \le b < a \le kn$ (so $a - b \in [kn - 1]$), $d_p(\iota_n(a), \iota_n(b)) \ge n$ holds if and only if $a \sim_k b$. Applying $(\iota_{n_1}, \dots, \iota_{n_d})$ to $S \cup \{0\}$ yields an independent set of size $k^d + 1$.
\end{proof}

\begin{lemma}\label{lem:kary-down}
If $B_k(n_1, \dots, n_d)$ is $k$-good and $1 \le m_i \le n_i$ for all $i \in [d]$, then $B_k(m_1, \dots, m_d)$ is $k$-good.
\end{lemma}

\begin{proof}
It suffices to reduce $n_1 \ge 2$ to $n_1 - 1$ via $\tau : [kn_1] \to [k(n_1 - 1)]$, defined by $\tau(x) := x$ if $x \le k(n_1 - 1)$ and $\tau(x) := x - k$ if $x > k(n_1 - 1)$, applied to coordinate $1$. Since $\tau(x) \equiv x \pmod k$, residue classes in $\Z_k^d$ (and cardinality $k^d$) are preserved, and $\tau(\partial_k[kn_1]) \subseteq \partial_k[k(n_1 - 1)]$. For $1 \le b < a \le kn_1$ with $a \sim_k b$, the only nontrivial case is $a > k(n_1 - 1) \ge b$:
\begin{itemize}[leftmargin=1.5em]
  \item If $a - b = 1$, then $a = k(n_1 - 1) + 1$, $b = k(n_1 - 1)$, and $\tau(b) - \tau(a) = k - 1$, which equals $1$ for $k = 2$ and lies in $[2, k - 1]$ for $k \ge 3$; thus $\tau(a) \sim_k \tau(b)$.
  \item If $a - b = kq + r$ with $q \ge 0$ and $2 \le r \le k - 1$, then $\tau(a) - \tau(b) = k(q - 1) + r$. When $q \ge 1$ we have $(\tau(a) - \tau(b)) \bmod k = r \in [2, k - 1]$, and when $q = 0$ we have $\tau(b) - \tau(a) = k - r \in [1, k - 2]$; in both cases $\tau(a) \sim_k \tau(b)$. \qedhere
\end{itemize}
\end{proof}

\begin{definition}\label{def:kary-exp}
For integers $k \ge 2$ and $m, a, b \ge 1$, a \emph{$k$-ary $(m; a, b)$-expansion} is a map $\psi : [km] \times \{0, \dots, k - 1\} \to [ka] \times [kb]$ such that:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $\psi(s, j) \bmod k \in \Z_k^2$ depends only on $(s \bmod k, j)$ and defines a bijection $\Z_k \times \{0, \dots, k - 1\} \to \Z_k^2$;
  \item if $s \in \partial_k[km]$, then $\psi(s, j) \in \partial_k B_k(a, b)$ for all $j$;
  \item for all $(s_1, j_1) \neq (s_2, j_2)$ with $s_1 \sim_k s_2$ (including $s_1 = s_2$), $\psi(s_1, j_1) \sim_k \psi(s_2, j_2)$.
\end{enumerate}
\end{definition}

Just as in Lemma~\ref{lem:comp}, applying a $k$-ary $(n_1; a, b)$-expansion to coordinate $1$ of a $k$-good box $B_k(n_1, \dots, n_d)$ produces a $k$-skeleton of size $k^{d+1}$ in $B_k(a, b, n_2, \dots, n_d)$.

\begin{proposition}\label{prop:kary-exp}
For every integer $k \ge 2$ and every integer $m \ge 1$, the map $\psi : [km] \times \{0, \dots, k - 1\} \to [k(m + k - 1)] \times [k^2 m]$ defined by
\[
  \psi(s, j) := (s + kj,\; ks - j)
\]
is a $k$-ary $(m; m + k - 1, km)$-expansion.
\end{proposition}

\begin{proof}
Write $(x, y) = (s + kj, ks - j)$. Clearly $1 \le x \le k(m + k - 1)$, $1 \le y \le k^2 m$, and $(x \bmod k, y \bmod k) = (s \bmod k, (-j) \bmod k)$ is a bijection, verifying~(1).

For~(2), let $s \in \partial_k[km]$. If $2 \le (s \bmod k) \le k - 1$, then $x \equiv s \pmod k$ lies in $\partial_k[k(m+k-1)]$. If $s = 1$, then $x = 1$ when $j = 0$, $y = 1$ when $j = k - 1$, and $y = k - j \in [2, k - 1]$ when $1 \le j \le k - 2$. If $s = km$, then $y = k^2 m$ when $j = 0$, $x = k(m + k - 1)$ when $j = k - 1$, and $y \bmod k = k - j \in [2, k - 1]$ when $1 \le j \le k - 2$. In every case $\psi(s, j) \in \partial_k B_k(m + k - 1, km)$.

For~(3), let $(s_1, j_1) \neq (s_2, j_2)$ with $s_1 \sim_k s_2$ and $(x_i, y_i) = \psi(s_i, j_i)$.
\begin{itemize}[leftmargin=1.5em]
  \item If $s_1 = s_2$, assume without loss of generality that $j_1 < j_2$; then $y_1 - y_2 = j_2 - j_1 \in [1, k - 1]$, so $y_1 \sim_k y_2$.
  \item If $s_1 - s_2 = 1$, then when $j_1 = j_2$ we have $x_1 - x_2 = 1$; when $j_1 > j_2$ we have $y_1 - y_2 = k - (j_1 - j_2) \in [1, k - 1]$; and when $j_1 < j_2$ we have $x_2 - x_1 = k(j_2 - j_1) - 1$, which equals $1$ for $k = 2$ and is congruent to $k - 1 \pmod k$ for $k \ge 3$.
  \item Suppose $s_1 - s_2 = kq + r$ with $q \ge 0$, $2 \le r \le k - 1$, and $k \ge 3$. When $q + j_1 - j_2 \ge 0$, we have $x_1 - x_2 = k(q + j_1 - j_2) + r > 0$ with residue $r \in [2, k - 1]$, so $x_1 \sim_k x_2$. Otherwise $j_2 - j_1 \ge q + 1 \ge 1$. If $j_2 - j_1 \ge 2$, then $y_1 - y_2 = k(s_1 - s_2) + (j_2 - j_1) > 0$ has residue $j_2 - j_1 \in [2, k - 1]$, so $y_1 \sim_k y_2$. If $j_2 - j_1 = 1$, then $q = 0$, $s_1 - s_2 = r$, and $x_2 - x_1 = k - r \in [1, k - 2]$, so $x_1 \sim_k x_2$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}\label{thm:kary-main}
Fix an integer $k \ge 2$, and define $(F_k(m))_{m \ge 0}$ by
\[
  F_k(0) := 1, \qquad F_k(m) := F_k(m - 1) + F_k\!\left(\left\lceil \frac{m - 1}{k} \right\rceil\right) \quad (m \ge 1).
\]
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item For every integer $n \ge 1$, set $m := \lceil (n - 1)/(k - 1) \rceil$ and $d_n^{(k)} := F_k(m)$; then the box $B_k(n^{d_n^{(k)}})$ is $k$-good, whence $\alpha(E_{(kn+1)/n}^{\boxtimes d_n^{(k)}}) \ge k^{d_n^{(k)}} + 1$ and $\Theta(E_{(kn+1)/n}) \ge (k^{d_n^{(k)}} + 1)^{1/d_n^{(k)}} > k$.
  \item For all $k \ge 2$ and all $m \ge 2$,
  \[
    \log F_k(m) \le \frac{(\log m)^2}{2 \log k} + \left(\frac{1}{2} + \frac{\log 3}{\log k}\right)\log m + \log 6 + \frac{\log k}{8}.
  \]
  \item For all $k \ge 2$ and all $m \ge \max(k^2, 8 k \log_k m)$,
  \[
    \log F_k(m) \ge \frac{(\log m)^2}{2 \log k} - \frac{\log m \cdot \log(8 \log_k m)}{\log k} - \log k.
  \]
\end{enumerate}
In particular, $\log d_n^{(k)} = \frac{(\log n)^2}{2 \log k} + O_k(\log n \log\log n)$, and for every $k \ge 3$, $d_n^{(k)} = b(2n - 2)^{1/\log_2 k + o(1)}$.
\end{theorem}

\begin{proof}
(1) The box $B_k(1) = [k]$ is $k$-good with skeleton $[k]$. Define $f_n^{(k)}(a) := 1$ ($a \ge n$) and $f_n^{(k)}(a) := f_n^{(k)}(a + k - 1) + f_n^{(k)}(ka)$ ($1 \le a < n$). Repeated applications of Proposition~\ref{prop:kary-exp} and Lemma~\ref{lem:kary-down} show that $B_k(n^{f_n^{(k)}(1)})$ is $k$-good. Both transitions preserve $a \equiv 1 \pmod{k - 1}$: writing $a = 1 + (k - 1)r$, we get $a + (k - 1) = 1 + (k - 1)(r + 1)$ and $ka = 1 + (k - 1)(kr + 1)$, while $a \ge n$ holds if and only if $r \ge m$. Thus $f_n^{(k)}(1) = g_m(0)$, where $g_m(r) := 1$ ($r \ge m$) and $g_m(r) := g_m(r + 1) + g_m(kr + 1)$ ($0 \le r < m$). For $m \ge 1$, set $\Delta_m(r) := g_m(r) - g_{m-1}(r)$ and $L := \lceil (m - 1)/k \rceil \le m - 1$, so $kr + 1 \ge m$ holds if and only if $r \ge L$. Then $\Delta_m(r) = 0$ for $r \ge m$, $\Delta_m(m - 1) = 1$, downward induction gives $\Delta_m(r) = 1$ for $L \le r \le m - 1$, and for $0 \le r < L$ both $r + 1$ and $kr + 1$ lie in $\{0, \dots, m - 1\}$, so $\Delta_m(r) = \Delta_m(r + 1) + \Delta_m(kr + 1)$. Hence $\Delta_m = g_L$ on $\{0, \dots, L\}$, so $g_m(0) - g_{m-1}(0) = g_L(0)$; induction on $m$ gives $g_m(0) = F_k(m)$, and Lemma~\ref{lem:kary-link} yields~(1).

(2) Since $F_k(0) = 1$, $F_k(1) = 2$, and $F_k$ is strictly increasing, summing the recurrence gives
\[
  F_k(m) = 1 + \sum_{j = 0}^{m - 1} F_k\!\left(\left\lceil \frac{j}{k} \right\rceil\right)
  \le 1 + m\, F_k\!\left(\left\lceil \frac{m - 1}{k} \right\rceil\right)
  \le (m + 1)\, F_k\!\left(\left\lceil \frac{m}{k} \right\rceil\right).
\]
Set $m_0 := m \ge 2$, $m_{j+1} := \lceil m_j/k \rceil = \lceil m/k^{j+1} \rceil$, and $L := \lceil \log_k m \rceil \ge 1$. Then $m_L = 1$, $F_k(m_L) = 2$, and for $0 \le j \le L - 1$ we have $m/k^j > 1$, so $m_j + 1 < 3m/k^j$. After $L$ iterations, we obtain $F_k(m) \le 2 \cdot 3^L m^L / k^{L(L-1)/2}$. Writing $L = \log_k m + \theta$ with $\theta \in [0, 1)$, we have $L\log_k m - L(L-1)/2 = (\log_k m)^2/2 + (\log_k m)/2 + \theta(1 - \theta)/2 \le (\log_k m)^2/2 + (\log_k m)/2 + 1/8$, and taking logarithms yields~(2).

(3) Assume $m \ge \max(k^2, 8 k \log_k m)$, so $\log_k m \ge 2$ and $u := \log_k(m/(8\log_k m)) \ge 1$. Set $\alpha := 1/(2\log_k m) \in (0, 1/4]$, $S := \lfloor u \rfloor \ge 1$, $m_0 := m$, and $m_{s+1} := \lceil (1 - \alpha)m_s / k \rceil$. Inductively $m_s \ge ((1 - \alpha)/k)^s m$. For every $0 \le s \le S - 1$, $s < u < \log_k m$ gives $(1 - \alpha)^s \ge 1 - s\alpha > 1/2$, so $m_s \ge m/(2k^s)$ and $\alpha m_s \ge m/(4(\log_k m)k^{S-1}) \ge 2k \ge 4$. Each $j \in \{\lceil (1 - \alpha)m_s \rceil, \dots, m_s - 1\}$ satisfies $\lceil j/k \rceil \ge m_{s+1}$, and the count of such $j$ is $\lfloor \alpha m_s \rfloor \ge \frac{1}{2}\alpha m_s \ge m/(8(\log_k m)k^s)$, whence $F_k(m_s) \ge \frac{m}{8(\log_k m)k^s} F_k(m_{s+1})$. The product over $0 \le s < S$ yields $F_k(m) \ge k^{Su - S(S-1)/2}$. On $[u - 1, u]$, the concave quadratic $q(t) := t(u + 1/2) - t^2/2$ attains its minimum at $t = u - 1$, where $q(u - 1) = u^2/2 + u/2 - 1 > u^2/2 - 1$. Thus
\[
  \log F_k(m) \ge (\log k)\!\left(\frac{u^2}{2} - 1\right)
  \ge \frac{(\log m)^2}{2\log k} - \frac{\log m \cdot \log(8\log_k m)}{\log k} - \log k.
\]
If we substitute $\log m = \log n - \log(k - 1) + O_k(1/n)$ into~(2)--(3) and note that $d_n^{(2)} = F_2(n - 1) = b(2n - 2)$, we obtain the final asymptotic statements.
\end{proof}

Table~\ref{tab:kary} illustrates the dimension reduction for $k \ge 3$. For example, $B_3(1) \to B_3(3, 3) \to B_3(5, 9, 5, 9) \supseteq B_3(5^4)$ gives $\alpha(E_{16/5}^{\boxtimes 4}) \ge 82$ ($\Theta(E_{16/5}) \ge 82^{1/4} > 3.00918$), $d_6^{(3)} = 6$ gives $\alpha(E_{19/6}^{\boxtimes 6}) \ge 730$, and $B_4(1) \to B_4(4, 4) \to B_4(7, 16, 7, 16) \supseteq B_4(7^4)$ gives $\alpha(E_{29/7}^{\boxtimes 4}) \ge 257$ ($\Theta(E_{29/7}) \ge 257^{1/4} > 4.00389$).

By contrast, \cite[Theorem~1.7]{BPZ25} gives no lower bounds strictly above $M$ on $(M, M + \tfrac{1}{4})$ for $M \in \{3, 4\}$, nor strictly above $2$ on $(2, \tfrac{5}{2})$. In~\cite[Theorem~1.7]{BPZ25} (written here with subscripted parameters to avoid collision with $k$ and $n$ above), each bound has the form $\Theta_{\grp}(E_{p/q}) \ge p^{1/d_0}$ for integers $d_0, k_0, b_0 \ge 1$, $0 \le r_0 \le b_0$, and $s_0 \ge 0$, with $a_0 := k_0 b_0^{d_0} + s_0 b_0 + r_0$, $p = (k_0 a_0^{d_0} + r_0 s_0^{d_0})/(k_0 b_0^{d_0} + r_0)$, and $q = (k_0 b_0 a_0^{d_0 - 1} + r_0 s_0^{d_0 - 1})/(k_0 b_0^{d_0} + r_0)$. When $d_0 = 1$ we have $p/q \in \Z$. For $d_0 \ge 2$, set $\delta := \frac{1}{4}$ if $M \in \{3, 4\}$ and $\delta := \frac{1}{2}$ if $M = 2$. Clearing denominators in $p/q < M + \delta$ gives $k_0 a_0^{d_0-1}(a_0 - (M + \delta)b_0) < r_0 s_0^{d_0-1}(M + \delta - s_0)$. If $a_0 \le Mb_0$, then $p^{1/d_0} \le p/q \le a_0/b_0 \le M$; if instead $a_0 > Mb_0$, the inequality forces $s_0 \le M$ and fails for every $s_0 \in \{0, \dots, M\}$.

\begin{table}[ht]
\centering
\caption{Values of $d_n^{(k)} = F_k(\lceil (n - 1)/(k - 1) \rceil)$ certifying $\alpha(E_{(kn+1)/n}^{\boxtimes d}) \ge k^d + 1$.}
\label{tab:kary}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $k = 2$ (Zhu $r_n$) & $k = 3$ & $k = 4$ & $k = 5$ & $k = 10$ \\
\midrule
2 & 2 & 2 & 2 & 2 & 2 \\
3 & 4 & 2 & 2 & 2 & 2 \\
4 & 6 & 4 & 2 & 2 & 2 \\
5 & 10 & 4 & 4 & 2 & 2 \\
6 & 14 & 6 & 4 & 4 & 2 \\
10 & 46 & 12 & 6 & 6 & 2 \\
20 & 330 & 38 & 18 & 10 & 6 \\
50 & 9,042 & 284 & 82 & 44 & 12 \\
100 & 195,830 & 1,868 & 338 & 142 & 22 \\
500 & 1,955,133,450 & 569,288 & 30,906 & 6,610 & 362 \\
\bottomrule
\end{tabular}
\end{table}

\section{The \texorpdfstring{$P_0$}{P0}-matrix perturbation conjectures of Buys, Polak and Zuiddam}
\label{sec:p0}

For an invertible matrix $A \in \R^{d \times d}$, write $L(A) := A\Z^d$ for the lattice generated by the columns of $A$, and $\lambda_\infty(L(A)) := \min_{v \in L(A)\setminus\{0\}} \|v\|_\infty$ for its $L_\infty$ minimum distance. A matrix $M \in \R^{d \times d}$ is a \emph{$P_0$-matrix} if $\det(M_S) \ge 0$ for every subset $S \subseteq [d]$ (with $\det(M_\emptyset) := 1$). The following criterion for passing from lattices to subgroups is taken from~\cite[Lemmas~2.1 and~2.4]{BPZ25}; we include a short proof for completeness.

\begin{lemma}\label{lem:p0-crit}
Let $A, B \in \Z^{d \times d}$ and integers $p, q \ge 1$ with $p/q \ge 2$ satisfy $AB = p I_d$, $\det(B) = p$, and $A = q I_d + X$ where $X \in \R^{d \times d}$ is a $P_0$-matrix. Then $\lambda_\infty(L(A)) \ge q$ and $\alpha_{\grp}(E_{p/q}^{\boxtimes d}) \ge p$.
\end{lemma}

\begin{proof}
For every $y \in \R^d \setminus \{0\}$, there exists $i \in [d]$ with $y_i \neq 0$ and $y_i (Xy)_i \ge 0$: otherwise, on $S := \{j : y_j \neq 0\}$, setting $d_j := -(Xy)_j/y_j > 0$ gives $(X_S + \diag(d_j)) y_S = 0$, contradicting $\det(X_S + \diag(d_j)) = \sum_{T \subseteq S} \det(X_T) \prod_{j \in S \setminus T} d_j \ge \prod_{j \in S} d_j > 0$. Thus for every $y \in \Z^d \setminus \{0\}$, $\|Ay\|_\infty \ge |(Xy)_i + q y_i| \ge q|y_i| \ge q$, so $\lambda_\infty(L(A)) \ge q$. Since $p\Z^d = AB\Z^d \subseteq L(A) \subseteq \Z^d$, the quotient $H := L(A)/p\Z^d \le \Z_p^d$ has order $[L(A) : p\Z^d] = |\det(B)| = p$, and every nonzero $u \in H$ has a centered representative $v \in (-p/2, p/2]^d \cap (L(A) \setminus \{0\})$, so $\max_i d_p(u_i, 0) = \|v\|_\infty \ge q$.
\end{proof}

Now fix integers $d \ge 3$, $b \ge 1$, and $k, t, r \ge 0$ with $k + t \ge 1$. Set
\[
  s := t b^{d-2}, \qquad a := k b^d + t b^{d-1} + r, \qquad D := \frac{a - r}{b} = k b^{d-1} + t b^{d-2} \in \Z_{\ge 1},
\]
\[
  p' := a^{d-2}(ka + tD) \in \Z_{\ge 1}, \qquad q' := \frac{b p'}{a} = a^{d-3}\bigl(kba + t(a - r)\bigr) \in \Z_{\ge 1}.
\]
Let $N \in \Z^{d \times d}$ be the lower-shift matrix ($N_{i, j} = 1$ if $i = j + 1$, else $0$), let $E_{i, j}$ be the standard matrix units, and set $C_b := \frac{1}{b} N$ and $\tilde{C}_b := \frac{1}{b}(N - E_{d, d-1})$. Let $B = B_{d, k, b, r, s} \in \Z^{d \times d}$ be the matrix of~\cite[Definition~3.11]{BPZ25}:
\[
  B_{i, j} := \begin{cases}
    D & \text{if } i = j, \\
    -r b^{j - i - 1} & \text{if } i < j, \\
    k b^{d - (i - j + 1)} & \text{if } i > j,
  \end{cases}
  \qquad B' := B + s \tilde{C}_b (I_d - C_b)^{-1}.
\]
Since $(I_d - C_b)^{-1} = \sum_{\nu = 0}^{d - 1} C_b^\nu$, the $(i, j)$ entry of $s\tilde{C}_b(I_d - C_b)^{-1}$ equals $t b^{d - 2 - (i - j)}$ for $1 \le j < i \le d - 1$ (where $d - 2 - (i - j) \ge 0$) and $0$ otherwise; hence $B' \in \Z^{d \times d}$. Define the sparse integer matrix
\[
  X' := -\frac{p'}{a} \sum_{i = 2}^{d - 1} E_{i, i-1} - k a^{d-2} E_{d, d-1} + r t a^{d-3} E_{d, d} + r t b^{d-2} a^{d-3} E_{1, d-1} + r a^{d-2} E_{1, d}
\]
and set $A' := q' I_d + X' \in \Z^{d \times d}$.

\begin{theorem}\label{thm:bpz-pert}
For all integers $d \ge 3$, $b \ge 1$, $k, t, r \ge 0$ with $k + t \ge 1$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $\det(B') = p'$ and $A' B' = p' I_d$, so $A' = p'(B')^{-1} \in \Z^{d \times d}$.
  \item The principal minors of $X' = A' - q' I_d$ are given for all $S \subseteq [d]$ by
  \[
    \det(X'_S) = \begin{cases}
      1 & \text{if } S = \emptyset, \\
      r t a^{d-3} & \text{if } S = \{d\}, \\
      r t b^{d-2} (p'/a)^{d-2} a^{d-3} & \text{if } S = \{1, \dots, d-1\}, \\
      r (p'/a)^{d-2}\bigl(r t^2 b^{d-2} a^{2d-6} + k a^{2d-4}\bigr) & \text{if } S = \{1, \dots, d\}, \\
      0 & \text{otherwise.}
    \end{cases}
  \]
  In particular, $X'$ is a $P_0$-matrix.
  \item Whenever $a/b \ge 2$, we have $\lambda_\infty(L(A')) = q'$ and
  \[
    \alpha_{\grp}\!\left(E_{p'/q'}^{\boxtimes d}\right) \ge p' = \left(\frac{a}{b}\right)^d\left(1 - \frac{r}{a} - \frac{r t b^{d-1}}{a^2}\right).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Let $S_{k, r} := k N - r E_{1, d}$ and $Q := S_{k, r} - k b I_d = -k b(I_d - C_b) - r E_{1, d}$, so $\det(Q) = (-kb)^d + (-1)^{d-1}(-r) k^{d-1} = (-1)^d k^{d-1}(k b^d + r)$. Direct entrywise computation gives $BQ = s S_{k, r} - ka I_d = -ka I_d + ks N - rs E_{1, d}$: for $j < d$, $(BQ)_{i,j} = k B_{i, j+1} - kb B_{i, j}$ vanishes unless $i = j$, where it equals $-ka$, or $i = j + 1$, where it equals $ks$; for $j = d$, $(BQ)_{i, d} = -r B_{i, 1} - kb B_{i, d}$ equals $-rs$ for $i = 1$, $0$ for $2 \le i \le d-1$, and $-ka$ for $i = d$. Meanwhile, $(I_d - C_b)^{-1} e_1 = (1, b^{-1}, \dots, b^{-(d-1)})^T$ gives $\tilde{C}_b(I_d - C_b)^{-1} e_1 = (0, b^{-1}, \dots, b^{-(d-2)}, 0)^T$, so
\[
  s \tilde{C}_b(I_d - C_b)^{-1} Q = -k s(N - E_{d, d-1}) - r s \sum_{i = 2}^{d - 1} b^{-(i - 1)} E_{i, d}.
\]
When we add $BQ$, the $ksN$ terms cancel on rows $2, \dots, d - 1$, leaving
\[
  M := B' Q = -ka I_d + k t b^{d-2} E_{d, d-1} - r t \sum_{i = 1}^{d - 1} b^{d - 1 - i} E_{i, d}.
\]

\emph{(1)} Columns $1, \dots, d - 2$ of $M$ have nonzeros only on the diagonal, equal to $-ka$, so $M$ is block upper-triangular with diagonal blocks $(-ka) I_{d-2}$ and $\begin{pmatrix} -ka & -rt \\ k t b^{d-2} & -ka \end{pmatrix}$. Thus
\[
  \det(M) = (-ka)^{d-2}(k^2 a^2 + k r t^2 b^{d-2}) = (-1)^d k^{d-1} a^{d-2}(k a^2 + r t^2 b^{d-2}).
\]
With $U := k b^d + r$, we have $a = U + t b^{d-1}$, whence
\[
  k a^2 + r t^2 b^{d-2} = k U^2 + 2 k t b^{d-1} U + t^2 b^{d-2}(k b^d + r) = U(ka + tD).
\]
Hence $\det(B')\det(Q) = p'\det(Q)$ as polynomials in $(k, b, r, t)$. After cancelling $\det(Q) \neq 0$ in $\Z[k, b, r, t]$, we obtain $\det(B') = p'$ for all integers $k \ge 0$, including $k = 0$.

Next we check $A' M = p' Q$ row by row, using $b p' = a q'$ and $q' + r t a^{d-3} = a^{d-2}(kb + t)$:
\begin{itemize}[leftmargin=1.5em]
  \item Row $i \in \{2, \dots, d - 1\}$: for $j \le d - 1$, $(A' M)_{i, j} = kp'\delta_{j, i-1} - kbp'\delta_{j, i} = p' Q_{i, j}$; for $j = d$, $(A'M)_{i, d} = \frac{rt b^{d-1-i}}{a}(bp' - aq') = 0 = p' Q_{i, d}$.
  \item Row $d$: for $j \le d - 2$, $(A' M)_{d, j} = 0$; for $j = d - 1$, $(-ka^{d-2})(-ka) + a^{d-2}(kb + t)(k t b^{d-2}) = k a^{d-2}(ka + tD) = kp' = p' Q_{d, d-1}$; for $j = d$, $(-ka^{d-2})(-rt) + (q' + rt a^{d-3})(-ka) = -kaq' = -kbp' = p' Q_{d, d}$.
  \item Row $1$: $(A'M)_{1, 1} = -kaq' = -kbp'$; $(A'M)_{1, j} = 0$ for $2 \le j \le d - 2$; $(A'M)_{1, d-1} = (rt b^{d-2} a^{d-3})(-ka) + (r a^{d-2})(kt b^{d-2}) = 0$; and $(A'M)_{1, d} = -rt b^{d-2}(q' + rt a^{d-3}) - rka^{d-1} = -r a^{d-2}(t b^{d-2}(kb + t) + ka) = -r p' = p' Q_{1, d}$.
\end{itemize}
After cancelling $Q$ over $\Q(k, b, r, t)$, we obtain the polynomial identity $A' B' = p' I_d$ for all integers $(k, b, r, t)$.

\emph{(2)} In the sparsity digraph $\mathcal{D}$ of $X'$ on $[d]$, every arc strictly decreases the vertex index except the self-loop $d \to d$ and the two arcs $1 \to d - 1$ and $1 \to d$. Thus $\mathcal{D}$ has exactly three simple directed cycles: the $1$-cycle $(d)$ of weight $r t a^{d-3}$, the $(d-1)$-cycle $C_{d-1} = (d-1 \to \dots \to 1 \to d-1)$ with permutation sign $(-1)^{d-2}$ and weight product $(-p'/a)^{d-2} r t b^{d-2} a^{d-3}$, and the $d$-cycle $C_d = (d \to d-1 \to \dots \to 1 \to d)$ with permutation sign $(-1)^{d-1}$ and weight product $(-p'/a)^{d-2}(-ka^{d-2})(ra^{d-2})$. Consequently, the only nonempty subsets $S \subseteq [d]$ admitting a cycle cover in $\mathcal{D}$ are $\{d\}$, $\{1, \dots, d-1\}$, and $\{1, \dots, d\}$ (covered by $\{C_{d-1}, (d)\}$ and $\{C_d\}$). The signed weight sums therefore produce the stated formulas, all of which are nonnegative.

\emph{(3)} Lemma~\ref{lem:p0-crit} gives $\lambda_\infty(L(A')) \ge q'$ and $\alpha_{\grp}(E_{p'/q'}^{\boxtimes d}) \ge p'$. Since $A' e_1 = (q', -p'/a, 0, \dots, 0)^T$ and $p'/a = q'/b \le q'$, we have $\|A' e_1\|_\infty = q'$, hence $\lambda_\infty(L(A')) = q'$. Finally, $b^d p'/a^d = ((a - r)a - rt b^{d-1})/a^2 = 1 - r/a - rt b^{d-1}/a^2$.
\end{proof}

\begin{corollary}\label{cor:bpz-conj}
For every integer $d \ge 3$ and every integer $\ell \ge 1$, taking $(k, b, r, t) = (\ell, 2, 1, 1)$ in Theorem~\ref{thm:bpz-pert} yields $s = 2^{d-2}$, $a = m = \ell 2^d + 2^{d-1} + 1$, $p' = \ell m^{d-1} + m^{d-2}(m - 1)/2$, $q' = 2p'/m$, $B'_{d,\ell} = B_{d,\ell} + 2^{d-2}\tilde{C}(I_d - C)^{-1}$, and $A'_{d,\ell} = p'(B'_{d,\ell})^{-1}$. Both conjectures of~\cite[Section~5, Perturbations]{BPZ25} hold for all $d \ge 3$ and $\ell \ge 1$: $(A'_{d,\ell}, B'_{d,\ell})$ satisfy $A'_{d,\ell} B'_{d,\ell} = p' I_d$, $\det(B'_{d,\ell}) = p'$, and $\lambda_\infty(L(A'_{d,\ell})) = q'$, and $A'_{d,\ell} - q' I_d$ is a $P_0$-matrix. In particular, this reproduces Bohman~\cite[Theorem~1.4]{Boh05}.
\end{corollary}

In addition, taking $(d, k, b, r, t) = (3, 1, 2, 1, 1)$ in Theorem~\ref{thm:bpz-pert} (that is, Corollary~\ref{cor:bpz-conj} at $(d, \ell) = (3, 1)$) gives $\alpha_{\grp}(E_{247/38}^{\boxtimes 3}) \ge 247$ with $247/38 = 13/2$. The resulting lower bound $247^{1/3} \approx 6.274305$ strictly exceeds every bound of~\cite[Theorem~1.7]{BPZ25} at $p/q \le 13/2$. Indeed, in the $(d_0, k_0, b_0, r_0, s_0)$-parameterization of~\cite[Theorem~1.7]{BPZ25} from Section~\ref{sec:kary}, when $d_0 = 1$ we have $p = p/q \le 6$. For $d_0 \ge 2$, clearing denominators in $p/q \le 13/2$ gives $k_0 a_0^{d_0-1}(a_0 - \frac{13}{2}b_0) \le r_0 s_0^{d_0-1}(\frac{13}{2} - s_0)$. Whenever $p^{1/d_0} > 6$, this forces $s_0 \le 6$, $d_0 \le 4$, $b_0 \le 6$, and $k_0 \le 6$, and the global maximum over these finitely many tuples is $245^{1/3} \approx 6.257325$, attained at $(d_0, k_0, b_0, r_0, s_0) = (3, 1, 2, 1, 2)$.

\section{Subgroup capacity near \texorpdfstring{$2$}{2} and the Thue--Morse sequence}
\label{sec:tm}

In~\cite[Problem~5.2]{BPZ25}, Buys, Polak, and Zuiddam ask whether $p/q \mapsto \sup_{a/b=p/q}\Theta_{\grp}(E_{a/b})$ is strictly increasing at $p/q = 2$, raising the possibility that it is constant on $[2, 2 + \varepsilon]$ for some $\varepsilon > 0$. As noted in Section~\ref{sec:kary}, their Theorem~1.7 gives no such bound for $p/q < 5/2$. We now lower the threshold for strict increase of the subgroup Shannon capacity below $5/2$, to the reciprocal of the Prouhet--Thue--Morse constant.

Let $(t_n)_{n \ge 0}$ be the Prouhet--Thue--Morse sequence, $t_n := s_2(n) \bmod 2 \in \{0, 1\}$, and let
\[
  \tau_{\TM} := \sum_{n = 0}^{\infty} \frac{t_n}{2^{n+1}} = 0.41245403364010759778\dots, \qquad
  \frac{1}{\tau_{\TM}} = 2.4245125964086549885\dots
\]
For $k \ge 0$, set $d_k := 2^k$, $u_k := t_0 \dots t_{d_k - 1} \in \{0, 1\}^{d_k}$, and $T_k := \sum_{n = 0}^{d_k - 1} t_n 2^{d_k - 1 - n}$. Let $\mu : \{0, 1\} \to \{0, 1\}^2$ be the Thue--Morse substitution $\mu(0) = 01$, $\mu(1) = 10$, extended to finite words by concatenation and to bi-infinite words $V \in \{0, 1\}^{\Z}$ by $(\mu(V))_{2i}(\mu(V))_{2i+1} := \mu(V_i)$ for every $i \in \Z$. Then $\sigma^{2j}(\mu(V)) = \mu(\sigma^j(V))$ for all $j \in \Z$, where $(\sigma(V))_i := V_{i+1}$. Write $\overline{w}$ for the bitwise complement of a word $w$; then $u_0 = 0$ and $u_{k+1} = u_k \overline{u_k} = \mu(u_k)$ give
\[
  T_0 = 0, \qquad T_{k+1} = (T_k + 1)(2^{d_k} - 1) \qquad (k \ge 0).
\]
For $k \ge 0$, let $U_k := (u_k \overline{u_k})^\infty = (u_{k+1})^\infty \in \{0, 1\}^{\Z}$, indexed so that $(U_k)_0 \dots (U_k)_{2d_k - 1} = u_k \overline{u_k}$; then $\sigma^{d_k}(U_k) = \overline{U_k}$ and $U_{k+1} = \mu(U_k)$. Write $0.W := \sum_{i=0}^\infty W_i 2^{-(i+1)}$ and $<_{\lex}$ for lexicographic order on right-infinite rays $\{0, 1\}^{\Z_{\ge 0}}$.

\begin{lemma}\label{lem:tm-lex}
Let $k \ge 0$ and $d_k = 2^k$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item For every $j \in \Z$ with $(\sigma^j(U_k))_0 = 0$, $\sigma^j(U_k) \le_{\lex} U_k$, with equality when $j \equiv 0 \pmod{2d_k}$.
  \item For every $W \in \{0, 1\}^{\Z}$ satisfying $\sigma^{d_k}(W) = \overline{W}$, there exists $j \in \{0, \dots, 2d_k - 1\}$ with $(\sigma^j(W))_0 = 0$ and $\sigma^j(W) \ge_{\lex} U_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
We proceed by induction on $k \ge 0$. For $k = 0$ we have $d_0 = 1$ and $U_0 = (01)^\infty$; any word with $\sigma(W) = \overline{W}$ is $(01)^\infty$ or $(10)^\infty$, which proves~(1) and~(2).

For $k \ge 1$, assume both parts hold for $k - 1$. For~(1), write $U_k = \mu(U_{k-1})$ and consider $\sigma^r(U_k)$ starting with $0$. If $r = 2j$ is even, then $\sigma^{2j}(U_k) = \mu(\sigma^j(U_{k-1}))$ forces $(\sigma^j(U_{k-1}))_0 = 0$, so by induction $\sigma^j(U_{k-1}) \le_{\lex} U_{k-1}$; since `01' $<_{\lex}$ `10', $\mu$ is strictly order-preserving, and hence $\sigma^{2j}(U_k) \le_{\lex} U_k$. If $r = 2j + 1$ is odd, then $(\sigma^{2j+1}(U_k))_0 = 0$ is the second bit of a block `10'. The following block is either `01' or `10', so $\sigma^{2j+1}(U_k)$ begins with `001' or `010', both strictly less than the prefix `011' of $U_k$.

For~(2), suppose for contradiction that $\sigma^{d_k}(W) = \overline{W}$ yet every shift $\sigma^j(W)$ starting with $0$ satisfies $\sigma^j(W) <_{\lex} U_k$. Note that $U_k$ starts with `01100110\dots' for $k = 1$ and with `01101001\dots' for $k \ge 2$.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{No `000' or `111':} Since $W_{i - d_k} = \overline{W_i}$ for all $i \in \Z$, every run of $1$'s has length at most $d_k$. Thus any `111' is preceded within $d_k$ steps by a `0', which produces a factor `0111' $>_{\lex}$ `0110\dots' $= U_k$, a contradiction. By complement symmetry, `000' is also absent.
  \item \emph{No `11(01)$^m$1' or `00(10)$^m$0' for $m \ge 1$:} Since `111' is absent, any `11(01)$^m$1' is immediately preceded by `0', so $W$ contains `011011' when $m = 1$ or `0110101' when $m \ge 2$. Both prefixes are strictly greater than `01100110\dots' and `01101001\dots', a contradiction. By complement symmetry, `00(10)$^m$0' is also absent.
  \item \emph{Factorization through $\mu$:} Since $d_k = 2^k$ is even for $k \ge 1$, the word $W$ cannot be strictly alternating (`(01)$^\infty$' or `(10)$^\infty$'), as that would imply $\sigma^{d_k}(W) = W \neq \overline{W}$. Hence $W$ contains at least one length-$2$ run (`00' or `11'), and all maximal runs have length $1$ or $2$. Two consecutive length-$2$ runs cannot both be `11', as the intervening alternating bits would form `11(01)$^m$1', and likewise they cannot both be `00', as that would form `00(10)$^m$0'. Thus the length-$2$ runs strictly alternate between `00' and `11'. Between `00' and `11' the intervening alternating string is either empty (of length~$0$, as in `0011') or starts with `1' and ends with `0', and similarly between `11' and `00' it is empty or starts with `0' and ends with `1'; in all cases its length is even. Therefore every length-$2$ run starts at an index of the same parity $p \in \{0, 1\}$. Set $W_1 := \sigma^{p+1}(W)$; then every length-$2$ run in $W_1$ starts at an odd index, so every aligned even pair $((W_1)_{2i}, (W_1)_{2i+1})$ is `01' or `10', and thus $W_1 = \mu(W')$ for a unique $W' \in \{0, 1\}^{\Z}$.
\end{itemize}
Because $\mu$ is injective, commutes with complementation, and satisfies $\sigma^{2j}(\mu(W')) = \mu(\sigma^j(W'))$, we have $\mu(\sigma^{d_{k-1}}(W')) = \sigma^{d_k}(W_1) = \overline{W_1} = \mu(\overline{W'})$, so $\sigma^{d_{k-1}}(W') = \overline{W'}$. Every shift $\sigma^j(W')$ starting with `0' satisfies $\mu(\sigma^j(W')) = \sigma^{2j}(W_1) <_{\lex} U_k = \mu(U_{k-1})$, hence $\sigma^j(W') <_{\lex} U_{k-1}$, contradicting the induction hypothesis for $k - 1$.
\end{proof}

\begin{theorem}\label{thm:tm-group}
For every integer $k \ge 1$, let $d_k = 2^k$, $N_k = 2^{d_k} + 1$, and
\[
  G_{2^k} := \bigl\{ u \cdot (1, 2, 4, \dots, 2^{d_k - 1}) \bmod N_k : u \in \Z_{N_k} \bigr\} \le \Z_{N_k}^{d_k}.
\]
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $G_{2^k}$ is a cyclic subgroup of $\Z_{N_k}^{d_k}$ of order $N_k = 2^{d_k} + 1$ whose $L_\infty$ minimum distance satisfies
  \[
    \min_{g \in G_{2^k} \setminus \{0\}} \max_{0 \le j < d_k} d_{N_k}(g_j, 0) = T_k + 1.
  \]
  In particular, $\alpha_{\grp}(E_{N_k / (T_k + 1)}^{\boxtimes 2^k}) \ge 2^{2^k} + 1$ and $\Theta_{\grp}(E_{N_k / (T_k + 1)}) \ge (2^{2^k} + 1)^{1/2^k} > 2$.
  \item The sequence $\lambda_k := (T_k + 1)/(2^{2^k} + 1)$ increases strictly for all $k \ge 0$, with
  \[
    \lambda_{k+1} - \lambda_k = \frac{2^{2^k} - 2T_k - 1}{(2^{2^{k+1}} + 1)(2^{2^k} + 1)} > 0, \qquad \lim_{k \to \infty} \lambda_k = \tau_{\TM}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Clearly $|G_{2^k}| = N_k$. For any $u \in \{1, \dots, 2^{d_k}\}$, let $w \in \{0, 1\}^{d_k}$ be the $d_k$-bit binary expansion of $u - 1$, and set $W := (w \overline{w})^\infty$, so $\sigma^{d_k}(W) = \overline{W}$. Then
\[
  0.W = \frac{(u - 1)2^{d_k} + (2^{d_k} - u)}{2^{2d_k} - 1} = \frac{u(2^{d_k} - 1)}{(2^{d_k} - 1)(2^{d_k} + 1)} = \frac{u}{N_k}.
\]
Since anti-periodic words contain infinitely many $0$'s and $1$'s (never terminating in $0^\infty$ or $1^\infty$), doubling modulo $1$ acts as the left shift $\sigma$, so $0.\sigma^j(W) = (2^j u \bmod N_k)/N_k$, and $X \mapsto 0.X$ strictly preserves $<_{\lex}$. Because $0.\sigma^{j + d_k}(W) = 1 - 0.\sigma^j(W)$,
\[
  \frac{1}{N_k} \max_{0 \le j < d_k} d_{N_k}(2^j u, 0) = \max_{\substack{0 \le r < 2d_k \\ (\sigma^r(W))_0 = 0}} 0.\sigma^r(W).
\]
By Lemma~\ref{lem:tm-lex}(2), this maximum is at least $0.U_k = (T_k + 1)/N_k$, with equality at $u = T_k + 1$ by Lemma~\ref{lem:tm-lex}(1). Since $t_0 = 0$, we have $T_k \le 2^{d_k - 1} - 1$, so $2(T_k + 1) \le 2^{d_k} < N_k$ and hence $N_k/(T_k + 1) > 2$.

(2) Substituting $T_{k+1} = (T_k + 1)(2^{d_k} - 1)$ directly gives the step formula; since $T_0 = 0$ and $T_k \le 2^{d_k - 1} - 1$ for $k \ge 1$, the numerator is at least $1$. Finally, $T_k/2^{d_k} < \tau_{\TM} < (T_k + 1)/2^{d_k}$ and $|\lambda_k - (T_k + 1)/2^{d_k}| < 2^{-d_k} \to 0$, so $\lambda_k \to \tau_{\TM}$.
\end{proof}

\begin{corollary}\label{cor:tm-thresh}
For every rational $p/q > 1/\tau_{\TM} = 2.4245125964086549885\dots$, there exists $k \ge 1$ with $(2^{2^k} + 1)/(T_k + 1) \le p/q$, and setting $a := p(2^{2^k} + 1)$ and $b := q(2^{2^k} + 1)$ gives
\[
  \alpha_{\grp}\!\left(E_{a/b}^{\boxtimes 2^k}\right) \ge 2^{2^k} + 1, \qquad
  \sup_{\substack{a', b' \in \Z_{\ge 1} \\ a'/b' = p/q}} \Theta_{\grp}(E_{a'/b'}) \ge (2^{2^k} + 1)^{1/2^k} > 2.
\]
\end{corollary}

\begin{proof}
Since $N_k/(T_k + 1) = 1/\lambda_k \searrow 1/\tau_{\TM}$, choose $k \ge 1$ with $p(T_k + 1) \ge q N_k$. The injective group homomorphism $\eta : \Z_{N_k} \hookrightarrow \Z_{p N_k}$, $\eta(x) := px \bmod (p N_k)$, satisfies $d_{p N_k}(\eta(x), 0) = p \cdot d_{N_k}(x, 0)$, so $\eta^{\times d_k}(G_{2^k})$ is a subgroup independent set of size $N_k = 2^{d_k} + 1$ in $E_{a/b}^{\boxtimes 2^k}$.
\end{proof}

The first four members of the family are: for $k = 1$, $N_1/(T_1+1) = 5/2$ with $G_2 = \langle(1, 2)\rangle \le \Z_5^2$, which reproduces Shannon's $C_5^2$ example; for $k = 2$, $17/7 \approx 2.428571$, giving $\alpha_{\grp}(E_{17/7}^{\boxtimes 4}) \ge 17$; for $k = 3$, $257/106 \approx 2.424528$, giving $\alpha_{\grp}(E_{257/106}^{\boxtimes 8}) \ge 257$; and for $k = 4$, $65537/27031 \approx 2.424512596648$, giving $\alpha_{\grp}(E_{65537/27031}^{\boxtimes 16}) \ge 65537$ with $27031/65537 \approx 0.412454033599$.

\begin{remark}\label{rem:sat-tm}
For an odd prime $p$ and threshold $q \le U := (p - 1)/2$, a cyclic subgroup $\langle (v_1, \dots, v_d) \rangle \le \Z_p^d$ achieves minimum distance at least $q$ if and only if the $d$ sets $\{t \in [U] : d_p(t v_i, 0) \ge q\}$ (each of size $U - q + 1$) cover $[U]$. Without loss of generality $v_1 = 1$, leaving a set-cover problem on $[U]$ with $d - 1$ additional multipliers. A necessary packing condition is $d(U - q + 1) \ge U$; we call $(p, q)$ \emph{feasible} when this inequality holds, and \emph{tight} when equality holds. We encoded this set-cover instance with a Sinz sequential cardinality counter and solved it exhaustively with CaDiCaL, confirming that no prime-order cyclic subgroup with $p > 2^d$ achieves $q/p > \tau_{\TM}$ in the following ranges: $d = 4$ with $17 \le p \le 30$; $d = 5$ with $33 \le p \le 60$, including the tight instance $(p, q) = (41, 17)$; $d = 6$ with $65 \le p \le 120$, where all $13$ feasible targets are unsatisfiable, including the tight instance $(p, q) = (73, 31)$; and $d = 7$ with $129 \le p \le 180$, where all $31$ feasible pairs are unsatisfiable. Hill-climbing searches over general cyclic subgroups ($d \le 10$), lattice perturbations $B = 2 I_d + E$ ($d \le 6$, covering $2{,}925$ lattices with $|\det B| > 2^d$), and $2$-group lattices ($d \le 6$) likewise found no ratio exceeding $\tau_{\TM}$.
\end{remark}

\section{An upper bound for expansions split by weight}
\label{sec:barrier}

How large can the smallest side of an $(m; a_1, \dots, a_k)$-expansion be? If we apply Zhu's $(m; m+1, 2m)$-expansion $k - 1$ times, always to the smallest side, we get an expansion with smallest side $m + k - 1$ for every $m \ge k - 1$ (a composition of expansions is an expansion, by the argument of Lemma~\ref{lem:comp}). The expansions of Proposition~\ref{prop:psi-mt} have smallest side at most $m + k - 2$. For $k = 4$ and every odd $m \ge 9$, Davis~\cite{Dav26} gave an expansion with smallest side $m + 4$. For $k = 2$, Mergen~\cite{Mer26} announced that every $(m; a_1, a_2)$-expansion with $a_1, a_2 > m$ has $\min_i a_i \le m + 1$. For every $k$, Davis~\cite{Dav26} proved that $\min_i a_i \le m + O_k(\sqrt m)$. In this section we show that the difference is bounded by a constant that depends only on $k$ if the expansion has a certain parity pattern.

Let $\psi$ be an $(m; a_1, \dots, a_k)$-expansion. For $s \in [2m]$ we call the points $\psi(s, i)$, $i \in [2^{k-1}]$, the \emph{layer} $s$, and we write $P_s \subseteq \{0, 1\}^k$ for the set of their residue vectors modulo $2$. The $2^k$ points $\psi(s, i)$ and $\psi(s+1, i)$ are distinct and pairwise related by $\sim$, so by parity they have different residue vectors. Hence $|P_s| = 2^{k-1}$, and $P_{s+1}$ is the complement of $P_s$. So $P_s = P_1$ for all odd $s$, and $P_s$ is the complement of $P_1$ for all even $s$. In Zhu's expansion and in Proposition~\ref{prop:psi-mt}, $P_1$ consists of the vectors with a fixed value in one coordinate. We say that $\psi$ is \emph{split by weight} if $P_1$ consists of all vectors with an even number of ones, or of all vectors with an odd number of ones. Equivalently, the parity of the coordinate sum of $\psi(s, i)$ depends only on $s$.

For $k \ge 1$ let $N(k)$ be the largest $n$ for which the box $B(n^k)$ is good.

\begin{lemma}[Zhu]\label{lem:nk}
$N(k) \le 2^{k-1}$ for every $k \ge 1$.
\end{lemma}

\begin{proof}
A skeleton of $B(n)$ consists of the points $1$ and $2n$, so $2n - 1 = 1$ and $N(1) = 1$. Let $k \ge 2$, and suppose that $B(n^k)$ is good for some $n > 2^{k-1}$. Zhu proved that if $B(n_1, \dots, n_j)$ is good and $n_j > 2^{j-1}$, then $B(n_1, \dots, n_{j-1})$ is good~\cite[Proposition~3.2]{Zhu25}. We apply this for $j = k, k-1, \dots, 2$ and get that $B(n)$ is good, a contradiction.
\end{proof}

\begin{theorem}\label{thm:weight-split}
Let $\psi$ be an $(m; a_1, \dots, a_k)$-expansion that is split by weight, and let $D := 2\lfloor m/2 \rfloor$. If $a_i > D$ for all $i \in [k]$, then the box $B(a_1 - D, \dots, a_k - D)$ is good. Consequently,
\[
  \min_i a_i \;\le\; D + N(k) \;\le\; m + 2^{k-1}.
\]
\end{theorem}

\begin{proof}
For $p \in P_s$ let $x_s(p)$ be the point in the layer $s$ with residue vector $p$. Let $e_i$ be the $i$-th unit vector. As $\psi$ is split by weight, $p + e_i \in P_{s \pm 1}$ (addition modulo $2$) for all $p \in P_s$ and $i \in [k]$. The points $x_s(p)$ and $x_{s \pm 1}(p + e_i)$ are related by $\sim$, and their residue vectors differ only in coordinate $i$, so their $i$-th coordinates differ by exactly $1$. If we go from layer $s$ to layer $s'$ in $|s - s'|$ such steps, with a fixed $i$ and with $s \equiv s' \pmod 2$, we get
\begin{equation}\label{eq:walk}
  |x_s(p)_i - x_{s'}(p)_i| \le |s - s'| \qquad \text{for all } p \in P_s \text{ and } i \in [k].
\end{equation}

Let $s_0$ be the odd number in $\{m, m+1\}$. Then $s_0 - 1 \le D$ and $2m - (s_0 + 1) \le D$. The layers $s_0$ and $s_0 + 1$ contain $2^k$ points, one for each residue vector, and these points are pairwise related by $\sim$. Let $x = x_{s_0}(p)$ be one of them in layer $s_0$. By~\eqref{eq:walk}, $|x_i - x_1(p)_i| \le D$ for all $i$. The point $x_1(p)$ lies in $\partial B(a_1, \dots, a_k)$, so there is an $i$ with $x_1(p)_i \in \{1, 2a_i\}$. As $x$ and $x_1(p)$ have the same residues, $x_i$ is odd and at most $D + 1$, or $x_i$ is even and at least $2a_i - D$. For a point $x_{s_0+1}(p)$ the same follows from the layer $2m$ in place of layer $1$.

Now we shorten every side. For an even number $D$ and $a > D$ define $\kappa_a : [2a] \to [2(a - D)]$ by
\[
  \kappa_a(x) := x - D \quad \text{if } D + 1 \le x \le 2a - D,
\]
and for the other $x$ let $\kappa_a(x) \in \{1, 2\}$ if $x \le D$ and $\kappa_a(x) \in \{2(a-D) - 1, 2(a-D)\}$ if $x > 2a - D$, in each case with $\kappa_a(x) \equiv x \pmod 2$. Then $\kappa_a$ preserves parity, and $|x - y| = 1$ implies $|\kappa_a(x) - \kappa_a(y)| = 1$; it suffices to check this at the pairs $(D, D+1)$ and $(2a - D, 2a - D + 1)$. If $x \le D + 1$ is odd then $\kappa_a(x) = 1$, and if $x \ge 2a - D$ is even then $\kappa_a(x) = 2(a - D)$. So if we apply $\kappa_{a_i}$ to the $i$-th coordinates of the $2^k$ points above, for all $i$, we get $2^k$ points of $\partial B(a_1 - D, \dots, a_k - D)$ that are pairwise related by $\sim$ and have different residue vectors. They form a skeleton.

For the last statement we may assume that $a_i > D$ for all $i$. By downward closure $B(n^k)$ is good for $n = \min_i a_i - D$, so $\min_i a_i \le D + N(k)$, and $N(k) \le 2^{k-1}$ by Lemma~\ref{lem:nk}.
\end{proof}

\begin{remark}\label{rem:weight-split}
The $(m; m+1, m+1)$-expansion that Zhu~\cite[Remark~2.7]{Zhu25} obtained from the construction of Bohman and Holzman~\cite{BH03} is split by weight. If we replace sides of an expansion that is split by weight by expansions that are split by weight, the result is again split by weight. So for all $m, j \ge 1$ there is an expansion with $2^j$ new sides $m + j$ that is split by weight.

The bound $D + N(k)$ in Theorem~\ref{thm:weight-split} is attained for $m = 1$ and every $k$: in a skeleton of $B(N(k)^k)$, the points whose residue vectors have even weight and the points whose residue vectors have odd weight form the two layers of such an expansion. It is also attained for every odd $m$ if $k = 2$ or $k = 4$, because $N(2) = 2$ and $N(4) = 3$~\cite[Section~3]{Zhu25}.

For $k \ge 5$ the bound $N(k) \le 2^{k-1}$ can be improved: by a theorem of Davis~\cite{Dav26} on words over odd cycles, a good box $B(n^k)$ satisfies $2n + 1 \le \pi k/\log 2$. So $N(k) < 2.27\,k$, and Theorem~\ref{thm:weight-split} gives $\min_i a_i < m + 2.27\,k$.
\end{remark}

\section{The complement of the Gr\"otzsch graph}
\label{sec:grotzsch}

In this section we improve the lower bound for the Shannon capacity of another small graph. The \emph{OR-power} $G^{\vee t}$ of a graph $G$ has the words of length $t$ over $V(G)$ as vertices, and two words are adjacent if in some coordinate their letters are adjacent in $G$. Its complement is $\overline{G}^{\boxtimes t}$. So $\alpha(\overline{G}^{\boxtimes t}) = \omega(G^{\vee t})$, and $\Theta(\overline G) = \sup_t \omega(G^{\vee t})^{1/t}$; this number is also called the Shannon OR-capacity of $G$.

The \emph{Mycielskian} $M(G)$ of a graph $G$~\cite{Myc55} has the vertices $x_v$, $y_v$ ($v \in V(G)$) and $z$, and the edges $x_u x_v$, $x_u y_v$ and $y_u x_v$ for $uv \in E(G)$, and $y_v z$ for $v \in V(G)$. Let $M_2 = K_2$ and $M_{r+1} = M(M_r)$. Then $M_3$ is the $5$-cycle, and $M_4 = M(C_5)$ is the \emph{Gr\"otzsch graph}. It has the vertices $x_i$, $y_i$ ($i \in \Z_5$) and $z$, and the edges $x_i x_{i+1}$, $y_i x_{i+1}$, $y_i x_{i-1}$ and $y_i z$ for $i \in \Z_5$. Simonyi~\cite[Theorem~3]{Sim20} showed that $\lim_{r \to \infty} \Theta(\overline{M_r}) = \lim_{k \to \infty} R(3; k)^{1/k}$, where $R(3; k)$ is the $k$-color Ramsey number of the triangle, and proved that $\Theta(\overline{M(C_5)}) \ge 28^{1/4} = 2.3003\ldots$ by a clique with $28$ vertices in $M(C_5)^{\vee 4}$~\cite[Theorem~4]{Sim20}. As far as we know, no better lower bound was published before. Csonka and Simonyi~\cite[Theorem~1]{CS24} showed that $\Theta(\overline{M(G)}) > \Theta(\overline G)$ for every graph $G$ for which $\Theta(\overline G)$ is attained at a finite power. Let $\overline\vartheta(G)$ be the Lov\'asz theta number of $\overline G$; then $\Theta(\overline G) \le \overline\vartheta(G)$ by~\cite{Lov79}. By~\cite[Theorem~2]{CS24}, $\overline\vartheta(M(G))$ is a function of $\overline\vartheta(G)$, and for $C_5$ this gives
\begin{equation}\label{eq:grotzsch-theta}
  \Theta(\overline{M(C_5)}) \le \overline\vartheta(M(C_5)) = 2.39970\ldots .
\end{equation}

\begin{theorem}\label{thm:grotzsch}
Let $G = M(C_5)$ be the Gr\"otzsch graph. Then $\alpha(\overline G^{\boxtimes 3}) = 13$ and $\alpha(\overline G^{\boxtimes 4}) \ge 29$. Hence $\Theta(\overline G) \ge 13^{1/3} = 2.35133\ldots$.
\end{theorem}

\begin{proof}
\emph{Lower bounds.} Table~\ref{tab:grotzsch} contains $13$ words $w_1, \dots, w_{13}$ of length $3$. For $i < j$ the entry in row $w_i$ and column $j$ is the first coordinate in which the letters of $w_i$ and $w_j$ are adjacent in $G$. As there is an entry for each of the $78$ pairs, the words form a clique in $G^{\vee 3}$. The check can be shortened: the map that replaces the index $i$ by $-i$ in the second coordinate and by $1 - i$ in the third coordinate is an automorphism of $G^{\vee 3}$. It exchanges $w_1$ and $w_2$, $w_3$ and $w_4$, $w_9$ and $w_{10}$, and $w_{12}$ and $w_{13}$, and it fixes the other five words. So it is enough to check $46$ of the $78$ pairs, one from each orbit of this map on the pairs.

\begin{table}[ht]
\centering\small
\caption{A clique with $13$ vertices in $M(C_5)^{\vee 3}$, with the first coordinate of adjacency for every pair.}
\label{tab:grotzsch}
\begin{tabular}{ll*{13}{c}}
\toprule
 & word & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 \\
\midrule
$w_{1}$ & $x_0\,x_2\,y_2$ &  & 2 & 1 & 1 & 3 & 3 & 1 & 3 & 2 & 3 & 1 & 2 & 3 \\
$w_{2}$ & $x_0\,x_3\,y_4$ &  &  & 1 & 1 & 3 & 3 & 1 & 3 & 3 & 2 & 1 & 3 & 2 \\
$w_{3}$ & $x_1\,x_2\,x_2$ &  &  &  & 2 & 1 & 3 & 3 & 1 & 2 & 3 & 3 & 2 & 3 \\
$w_{4}$ & $x_1\,x_3\,x_4$ &  &  &  &  & 1 & 3 & 3 & 1 & 3 & 2 & 3 & 3 & 2 \\
$w_{5}$ & $x_2\,z\,z$ &  &  &  &  &  & 1 & 3 & 2 & 1 & 1 & 2 & 2 & 2 \\
$w_{6}$ & $x_3\,x_0\,x_3$ &  &  &  &  &  &  & 1 & 1 & 2 & 2 & 1 & 2 & 2 \\
$w_{7}$ & $x_4\,z\,y_3$ &  &  &  &  &  &  &  & 2 & 1 & 1 & 2 & 2 & 2 \\
$w_{8}$ & $y_2\,y_0\,z$ &  &  &  &  &  &  &  &  & 2 & 2 & 3 & 1 & 1 \\
$w_{9}$ & $y_3\,x_1\,x_0$ &  &  &  &  &  &  &  &  &  & 3 & 2 & 1 & 1 \\
$w_{10}$ & $y_3\,x_4\,x_1$ &  &  &  &  &  &  &  &  &  &  & 2 & 1 & 1 \\
$w_{11}$ & $y_4\,y_0\,y_3$ &  &  &  &  &  &  &  &  &  &  &  & 1 & 1 \\
$w_{12}$ & $z\,y_1\,x_0$ &  &  &  &  &  &  &  &  &  &  &  &  & 3 \\
$w_{13}$ & $z\,y_4\,x_1$ &  &  &  &  &  &  &  &  &  &  &  &  &  \\
\bottomrule
\end{tabular}
\end{table}

The following $29$ words of length $4$ form a clique in $G^{\vee 4}$; the ancillary file \texttt{verify\_grotzsch.py} checks all $406$ pairs:
\begin{quote}\raggedright\small
$x_0x_2x_4z$, $x_0x_3zz$, $x_0y_2x_0z$, $x_0y_3y_4z$, $x_1x_2zx_4$, $x_1y_2y_4x_4$, $x_2x_1x_4y_2$, $x_2y_1x_0y_2$, $x_2zy_3x_2$, $x_3x_4zy_3$, $x_3y_4y_2y_3$, $x_3zy_3x_4$, $x_4x_3x_4x_1$, $x_4x_4zx_3$, $x_4y_3x_3x_1$, $y_1x_0x_2x_0$, $y_1x_1x_4x_2$, $y_1y_0x_1x_0$, $y_1y_1x_0x_2$, $y_2x_2zy_4$, $y_2y_2y_4y_4$, $y_3x_3x_4y_1$, $y_3y_3x_3y_1$, $y_3zy_3y_0$, $y_4y_4y_2x_3$, $y_4zy_0x_1$, $zx_0x_2y_0$, $zy_0x_1y_0$, $zzy_3y_3$.
\end{quote}

\emph{Upper bound for the third power.} The theta number is multiplicative under the strong product and at least the independence number~\cite{Lov79}, so $\omega(G^{\vee t}) \le \overline\vartheta(G)^t$. By~\cite[Theorem~2]{CS24}, applied to $C_5$ with $\overline\vartheta(C_5) = \sqrt5$,
\[
  \overline\vartheta(G) = \frac43 \sqrt5 \cos\Bigl(\frac13 \arccos\Bigl(1 - \frac{27}{4\sqrt5} + \frac{27}{20}\Bigr)\Bigr) - \frac{\sqrt5}3 + 1 = 2.39970\ldots,
\]
and $\overline\vartheta(G)^3 = 13.81\ldots < 14$. So $\omega(G^{\vee 3}) \le 13$.
\end{proof}

\begin{remark}\label{rem:grotzsch}
The bound $13^{1/3}$ is larger than $29^{1/4} = 2.3205\ldots$. Since $30 < 13^{4/3} < 31$, an improvement by the fourth power needs a clique with at least $31$ vertices, and by~\eqref{eq:grotzsch-theta} no clique in $G^{\vee 4}$ has more than $33$ vertices. For the second power, $\omega(G^{\vee 2}) = 5$, because $C_5$ is a subgraph of $G$, $\omega(C_5^{\vee 2}) = 5$ and $\overline\vartheta(G)^2 = 5.75\ldots < 6$. The cliques were found by a tabu search. We did not find a clique with $30$ vertices in $G^{\vee 4}$. The search is heuristic, so this does not show that there is none.
\end{remark}

\section{Open problems}
\label{sec:open}

\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
  \item \emph{Leading exponent of binary good boxes.} Theorem~\ref{thm:zhu-main} and Remark~\ref{rem:zhu-limits} show $\frac{1}{2} r_n < d_n < 0.8836\, r_n$ for $n \ge 3000$. Do binary good boxes $B(n^d)$ exist with $d = o(r_n)$, or even $\log d = o((\log n)^2)$? At small $n$, do good boxes $B(n^d)$ with $d < r_n$ exist for $n \in \{5, 6, 8\}$?
  \item \emph{Higher-arity $k$-ary expansions and Luo--Xu's $L_r(k)$.} For $k \ge 3$, do higher-arity $k$-ary box expansions improve on $d_n^{(k)}$ in Theorem~\ref{thm:kary-main}? Analogously, Proposition~\ref{prop:kary-exp} attains multiplier $r$ on $K_{(rn+1)/n} = \overline{E_{(rn+1)/n}}$, whose diameter is $2$ for all $r \ge 3$ and $n \ge 2$. Does a family of locally $r$-colorable graphs containing no bounded-diameter $(r+1)$-chromatic subgraph admit an expansion with multiplier $> 2$? Such a family would improve $L_r(k)$ in~\cite[Section~5]{LX26} from $\exp(\sqrt{2\log 2 \cdot \log k})$ toward $\exp(\sqrt{2\log r \cdot \log k})$.
  \item \emph{Strict monotonicity at points where $\Theta$ is not attained.} In Corollary~\ref{cor:strict-attained} we show that $p/q \mapsto \Theta(E_{p/q})$ increases strictly from the right at every point where $\Theta$ is attained at a finite power, including all integers $k \ge 2$ and $5/2$. Is $\Theta(E_{p/q})$ strictly increasing at every rational $a/b \ge 2$?
  \item \emph{Subgroup Shannon capacity below $1/\tau_{\TM}$.} To refine~\cite[Problem~5.2]{BPZ25}, we ask whether there exists a finite subgroup $G \le \T^d$ of order $> 2^d$ with $\min_{g \in G \setminus \{0\}} d_\infty(g, 0) > \tau_{\TM}$ (equivalently, $\sup_{a/b=p/q}\Theta_{\grp}(E_{a/b}) > 2$ for some rational $p/q < 1/\tau_{\TM}$), or whether $\tau_{\TM}$ is an exact barrier for subgroup capacity near $2$.
  \item \emph{The smallest side of an expansion.} Is there a constant $C_k$ such that $\min_i a_i \le m + C_k$ for every $(m; a_1, \dots, a_k)$-expansion? Davis~\cite{Dav26} proved $\min_i a_i \le m + O_k(\sqrt m)$ and remarks, at the end of the note on four outputs, that it is unresolved whether the gain over $m$ can be unbounded for fixed $k$. By Theorem~\ref{thm:weight-split} such a constant exists for expansions that are split by weight; there $C_k = 2^{k-1}$ is large enough. The examples at the beginning of Section~\ref{sec:barrier} show that $C_k \ge k - 1$ and $C_4 \ge 4$.
  \item \emph{The Gr\"otzsch graph.} Is $\Theta(\overline{M(C_5)})$ equal to the upper bound in~\eqref{eq:grotzsch-theta}? Csonka and Simonyi~\cite[Section~5, Problem~1]{CS24} ask the same question for $M(K_3)$.
\end{enumerate}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.


\begin{thebibliography}{99}

\bibitem{BH03}
T.~Bohman and R.~Holzman,
\emph{A nontrivial lower bound on the Shannon capacities of the complements of odd cycles},
IEEE Trans.\ Inform.\ Theory \textbf{49} (2003), no.~3, 721--722.

\bibitem{Boh05}
T.~Bohman,
\emph{A limit theorem for the Shannon capacities of odd cycles~II},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{133} (2005), no.~2, 537--543.

\bibitem{BPZ25}
P.~Buys, S.~Polak, and J.~Zuiddam,
\emph{A group-theoretic approach to Shannon capacity of graphs and a limit theorem from lattice packings},
IEEE Trans.\ Inform.\ Theory (2026), arXiv:2506.14654.

\bibitem{CS24}
B.~Csonka and G.~Simonyi,
\emph{Shannon capacity, Lov\'asz theta number and the Mycielski construction},
IEEE Trans.\ Inform.\ Theory \textbf{70} (2024), no.~11, 7632--7646; numbering of results follows arXiv:2312.09224v1.

\bibitem{Dav26}
C.~Davis,
\emph{Short monochromatic odd cycles and a simultaneous expansion}, with the notes \emph{A fixed number of new coordinates cannot give a fixed-factor expansion}, \emph{Four outputs can gain four on the shortest half-length} and \emph{A linear obstruction for cycle labels},
December 2026, \url{https://github.com/1337isnot1337/solved-conjectures/tree/3b89b5afbe4fcb9efadc402045f52a2634e04b31/research/erdos-609-short-odd-cycles}.

\bibitem{dBBZ24}
D.~de~Boer, P.~Buys, and J.~Zuiddam,
\emph{The asymptotic spectrum distance, graph limits, and the Shannon capacity},
arXiv:2404.16763 (2024; rev.\ 2026).

\bibitem{DJ17}
A.~N.~Day and J.~R.~Johnson,
\emph{Multicolour Ramsey numbers of odd cycles},
J.\ Combin.\ Theory Ser.~B \textbf{124} (2017), 56--63.

\bibitem{Lov79}
L.~Lov\'asz,
\emph{On the Shannon capacity of a graph},
IEEE Trans.\ Inform.\ Theory \textbf{25} (1979), no.~1, 1--7.

\bibitem{LX26}
S.~Luo and Z.~Xu,
\emph{Generalized short monochromatic odd cycles},
arXiv:2609.17773 (2026).

\bibitem{Mah40}
K.~Mahler,
\emph{On a special functional equation},
J.\ London Math.\ Soc.\ \textbf{15} (1940), 115--123.

\bibitem{Mer26}
G.~Mergen,
\emph{Subtree-freeing recurrences, binary-expansion optimality, and new lower bounds on the Shannon capacity of odd-cycle complements},
preprint, Agentic Information Theory, December 2026, \url{https://www.gokhanmergen.com/agentic-information-theory/papers/shannon-capacity-odd-cycle-complements.html}.

\bibitem{Myc55}
J.~Mycielski,
\emph{Sur le coloriage des graphs},
Colloq.\ Math.\ \textbf{3} (1955), 161--162.

\bibitem{Pol20}
S.~C.~Polak,
\emph{New Methods in Coding Theory: Error-Correcting Codes and the Shannon Capacity},
PhD thesis, University of Amsterdam, arXiv:2005.02945 (2020).

\bibitem{Sha56}
C.~E.~Shannon,
\emph{The zero error capacity of a noisy channel},
IRE Trans.\ Inform.\ Theory \textbf{2} (1956), no.~3, 8--19.

\bibitem{Sim20}
G.~Simonyi,
\emph{On colorful edge triples in edge-colored complete graphs},
Graphs Combin.\ \textbf{36} (2020), 1623--1637; numbering of results follows arXiv:1812.06706v1.

\bibitem{Zhu25}
D.~G.~Zhu,
\emph{An improved lower bound on the Shannon capacities of complements of odd cycles},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{153} (2025), no.~4, 1751--1759; numbering of results follows arXiv:2402.10025v3.

\end{thebibliography}
\end{document}